\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem,xcolor,tikz,caption,booktabs}
\usetikzlibrary{arrows.meta}
\definecolor{navy}{RGB}{26,56,88}
\definecolor{teal}{RGB}{0,103,101}
\usepackage[colorlinks,linkcolor=navy,citecolor=teal,urlcolor=navy,
 pdftitle={Optimal Random-Order Load Balancing on Unrelated Machines},
 pdfauthor={Xin Cheng, Michal Feldman, Bo Peng,
           Zhihao Gavin Tang}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=*,topsep=.4em,itemsep=.25em,parsep=0pt}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}%
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Gr}{\mathsf{Greedy}}
\newcommand{\EarlyLoad}{L^{\mathrm{E}}}
\newcommand{\PrimaryLoad}{L^{\mathrm{P}}}
\newcommand{\FallbackLoad}{L^{\mathrm{F}}}
\newcommand{\ExcLoad}{L^{\mathrm{exc}}}
\newcommand{\Makespan}{L_{\max}}
\newcommand{\roundd}[1]{\lfloor #1\rfloor_{\!2}}
\newcommand{\linkdoi}[2]{\href{https://doi.org/#1}{#2}}
\allowdisplaybreaks[1]

\title{\Large\bfseries Optimal Random-Order Load Balancing on Unrelated Machines}

\author{%
  Xin Cheng\thanks{Shanghai University of Finance and Economics.
    \texttt{2024214437@stu.sufe.edu.cn}}%
  \and
  Michal Feldman\thanks{Tel Aviv University.
    \texttt{mfeldman@tauex.tau.ac.il}}%
  \and
  Bo Peng\thanks{Tel Aviv University.
    \texttt{ahqspbo@gmail.com}}%
  \and
  Zhihao Gavin Tang\thanks{Shanghai University of Finance and Economics.
    \texttt{tang.zhihao@mail.shufe.edu.cn}}%
}

\date{}

\begin{document}

\maketitle
\vspace{-1em}

\begin{abstract}
\vspace{0.2em}
We give a deterministic online algorithm for makespan
minimization on $m$ unrelated machines when jobs arrive
in uniformly random order. Our algorithm achieves an
expected competitive ratio of $O(\sqrt{\log m})$,
matching the lower bound of Im, Kumar, Li, Petety,
and Purohit for randomized algorithms on unit-weight
trees. The same guarantee holds with high probability.
The algorithm requires no prior knowledge beyond $m$
and runs in near-linear time on every arrival order.

For unit jobs with known horizon and optimum makespan, a natural rule warms up
with greedy, follows an optimal prefix schedule up to a machine quota, and
assigns rejected jobs greedily. This achieves the optimal ratio with two
choices per job, whereas with three choices it can lose an extra
$\Theta(\log\log m)$ factor. To avoid this loss on unrelated machines, our
algorithm maintains order-independent machine prices that define a fractional
schedule on each prefix and restrict where rejected jobs can go. Using the
early arrival order, it rounds each prefix schedule into a primary machine and
a short list of alternatives. In the analysis, we trace the resulting
assignments backwards and compare each rejected job against its arrival list, either finding a lightly loaded alternative or charging price
changes on machines available at its arrival.
\end{abstract}

\section{Introduction}\label{sec:intro}

In online load balancing, each job reveals its processing time on each
eligible machine when it arrives, and we must assign it immediately and
irrevocably. The objective is to minimize the maximum load on any
machine, or \emph{makespan}. With $m$ unrelated machines and adversarial arrivals,
the optimal competitive ratio is
$\Theta(\log m)$~\cite{aspnes,azar}. The lower bound
holds even for unit-weight \emph{graph balancing}
(see, e.g.,~\cite{bpss,im}), where each job is an edge
and must be assigned to one of its two endpoints.

How much does a random arrival order help? Even on graphs, it matters
what is random. When edges are sampled independently and uniformly
from a known base graph, Bansal, Prabhu, Singla, and
Sundaram~\cite{bpss} obtain a tight $O(\log\log m)$ bound. In the
\emph{random-order model}, an adversary fixes the multiset of jobs and
only their order is random, while the algorithm does not know the multiset.
Im, Kumar, Li, Petety, and Purohit~\cite{im} proved an
$\Omega(\sqrt{\log m})$ lower bound even for randomized algorithms on
unit-weight trees, and gave an $O(\log m/\log\log m)$ upper bound for
unrelated machines.

We resolve the competitive ratio of random-order load balancing on unrelated
machines up to a constant factor, showing that the $\Omega(\sqrt{\log m})$
lower bound on unit-weight trees can be matched deterministically even in the
most general unrelated-machine setting. Moreover, our algorithm knows only $m$,
succeeds with high probability as well as in expectation, and runs in
near-linear time on every arrival order.

\paragraph{Model and main result.}
An adversary fixes a multiset of $n$ jobs on $m\ge 2$ machines (the case $m=1$
is trivial). Each job $e$ specifies a nonempty set $S_e\subseteq[m]$ of
eligible machines and a finite processing time $P_{ei}\ge 0$ for each
$i\in S_e$. The jobs arrive in a uniformly random permutation. Upon seeing $e$,
the algorithm irrevocably chooses $\sigma(e)\in S_e$. For the analysis we assign
distinct labels to job occurrences, though identical records remain
indistinguishable to the algorithm. Let $E=\sum_e|S_e|$ be the number of
eligible job-machine pairs. For an assignment $\sigma$, the load on machine
$i$, the makespan, and the offline optimum are
\[
 L_i(\sigma)=\sum_{e:\,\sigma(e)=i}P_{ei},\qquad
 \Makespan(\sigma)=\max_{i\in[m]}L_i(\sigma),\qquad
 \OPT=\min_\sigma \Makespan(\sigma).
\]

\begin{theorem}\label{thm:main}
There is a deterministic online algorithm that requires no prior knowledge of
the input beyond $m$. For every instance on $m\ge 2$ unrelated machines under a
uniformly random arrival order, its makespan $\Makespan$ satisfies, for an
absolute constant $C$,
\[
 \E \Makespan\le C\sqrt{\log m}\,\OPT,\qquad
 \Pr\!\left[\Makespan>C\sqrt{\log m}\,\OPT\right]\le m^{-3}.
\]
On every arrival order, the algorithm uses $\widetilde O(m+n+E)$ arithmetic
operations and comparisons.\footnote{See Appendix~\ref{sec:time} for the computational model and implementation.}
\end{theorem}

\subsection{Technical Overview}\label{sec:overview}

We develop the algorithm in stages. Starting with unit-weight jobs and a known
horizon and optimum, we first show why a warm-up followed by a quota-capped
prefix optimum achieves $O(\sqrt{\log m})$ for two choices per job, and why a
third choice breaks this argument. To overcome this barrier, we introduce
dynamic, order-independent machine prices that restrict fallback choices and
let us charge greedy decisions across price changes via a coupled price--load
potential. Moving to unrelated machines, we replace exact prefix optima with a
smooth fractional schedule, bound prices through an area potential, and round
the schedule deterministically using the early arrival order.

\paragraph{Following a moving optimum.}
A prefix optimum can reassign earlier jobs as new ones arrive, whereas an online
algorithm can only follow its choice for the new job without moving past ones. Consider first a graph with $n$
distinct edges and $\OPT=1$, and suppose we know both parameters. When edge
$e_t$ arrives, compute a canonical optimum on the unordered prefix $F_t$ and
send $e_t$ to the endpoint it selects. Call that endpoint the \emph{primary}
$\pi_t$. Conditional on $F_t$, each edge is equally likely to be last. Since
the optimum assigns at most one edge to a given vertex, the probability that
a fixed vertex is the primary at time $t$ is at most $1/t$.

On a star this bound can be tight at every step: if the solver assigns the
edge with the largest leaf index in $F_t$ to the center and all other edges to
their leaves, each new record moves the old record to its leaf in the prefix
optimum, whereas online the old record stays at the center. The center
therefore receives $\sum_{t=1}^{m-1}1/t=\Theta(\log m)$ edges in expectation.

We skip the largest terms of this harmonic sum by assigning the first
$s=\lfloor n/R\rfloor$ edges greedily to their less loaded endpoints.
During this warm-up the potential $\sum_i R^{L_i}$ has expectation
$O(m)$, where $L_i$ is the current load on machine $i$, so the
maximum early load is $O(\log_R m)$ with high probability. The
remaining harmonic sum is $O(\ln R)$, and balancing the two bounds gives
\begin{equation}\label{eq:scale}
 a=\bigl\lceil\sqrt{\log_2(2m)}\bigr\rceil,\qquad R=2^a.
\end{equation}
We now expect only $O(a)$ recommendations at each vertex. To control
the maximum, we accept only the first $O(a)$ recommendations per vertex
and send each rejected edge to the endpoint with smaller \emph{fallback load},
counting only previously rejected edges. We call this rule \emph{late greedy}.

\paragraph{What changes with a third choice.}
Orient each edge toward its endpoint in a fixed offline optimum.
If a vertex receives two edges from late greedy, at least one points
away from it, and at the time of that assignment the other endpoint had
at least as much fallback load. Starting with the last two such edges
and repeating this argument backwards loses at most two units of
load per step, so a load of $2a$ yields a directed trail of length $a$.
Because every edge on the trail was rejected at one of its endpoints and the
offline indegree is at most one, the trail meets $\Omega(a)$ distinct vertices
that exhausted their quotas. For any fixed set of that size, simultaneous
exhaustion occurs with probability $\exp(-\Omega(a^2))$, which defeats a union
bound over trails.

With three choices, however, a job on $\{r,u,h\}$ can be rejected at $h$, sent
by late greedy to $r$, and assigned offline to $u$, allowing a single exhausted
machine $h$ to account for many steps between other machines.
In fact, for a fixed lexicographic prefix solver, unrestricted late
greedy can incur makespan $\Omega(a\ln a)$ even when $\OPT=1$
(Theorem~\ref{thm:unit}).

\paragraph{Which machines should late greedy see?}
The proof of our matching $O(a\ln(2a))$ upper bound for unrestricted fallback
(Theorem~\ref{thm:unit}) shows where this extra factor arises and suggests a
restriction. With the whole input in hand, we can partition the machines into
$O(a)$ ordered bands so that replaying any subsequence of rejected jobs using
only each job's first available band has height $O(\ln a)$ with high
probability; comparing unrestricted greedy with these replays, however, pays a
full replay height \emph{per band} (Section~\ref{sec:third}).

To avoid this loss, we restrict greedy online, and we must \emph{enforce} the
restriction rather than use it only in the analysis.
Suppose a job has three options with fallback loads $(2,2,1)$ and we list only
the first two. Unrestricted greedy makes a sensible local choice (the third
machine), but a backward search for jobs that reached the third machine will
miss this one if it checks only lists containing that machine; adding the
receiver retrospectively would make the list depend on the very loads we are
trying to reconstruct.

Instead, we form a list $C_t$ solely from $F_t$ and $e_t$ and require late
greedy to pick from $C_t$. Exposing the permutation backwards, the ordered
suffix fixes $F_t$, so we can count how many jobs in $F_t$ would list a given
machine if they arrived last. This bounds the chance that the machine receives
a fallback job even though neither the quota decisions nor the earlier loads
are known.

\paragraph{Implementing the restriction via dynamic prices.}
To construct prefix-determined lists that stay small without discarding good
alternatives, we assign each machine a dynamic price $q_i\ge 1$ that rises
whenever too many jobs in the current prefix designate $i$ as their cheapest
option or retain $i$ within a factor $R$ of their minimum price. Because the
stabilization rule converges to the coordinatewise-minimal stable price vector,
the resulting prices depend only on the unordered prefix $F_t$. For $\OPT=1$,
stability guarantees both that at most $O(1)$ jobs designate any given machine
$i$ as cheapest, and that at most $O(R)$ jobs in $F_t$ include $i$ on their
fallback list if queried as the last arrival.

The probability that a given machine appears on the list
at time $t$ is bounded by $O(R/t)$. This bound alone
is too weak to control the backward search. A rejection, however, tells us considerably more. Its
primary must already have received $\Omega(a)$ proposals.
At each earlier position $h$, the probability of proposing
to that machine is only $O(1/h)$.
By setting the quota sufficiently high, we can compensate
for the factor $R=2^a$ incurred when the search encounters
a new primary. The main difficulty is that the search itself depends
on the earlier assignments. We overcome this dependence
by counting possible witnesses to a large history,
without conditioning on the actual quota decisions.
This bounds the number of jobs needed to explain any
machine's fallback load by $O(a^2)$ with high probability
(Section~\ref{sec:unithist}).

\paragraph{One schedule for each price change.}
Even $O(a^2)$ jobs could trivially overload a single machine; to turn this
history bound into an $O(a)$ load bound, we compare each greedy decision against
alternatives on its arrival list. Each prefix $F_h$ supplies a low-load
comparison schedule (mapping each job to its cheapest machine on $F_h$), yet
neither static choice works: comparing each job against its arrival-time
schedule mixes distinct prefixes (so no single load bound applies), whereas
comparing against the final schedule may reference machines that were too
expensive to appear on the job's arrival list.

Instead, we split each job's comparison across the successive prefixes at which
its minimum price rises. Because an omitted machine initially
cost more than $R$ times the minimum price and prices are nondecreasing, the
current cheapest machine stays \emph{inside the arrival list} until the minimum
price grows by a factor of $R$. Setting $c_i=q_i^{-1/a}$ converts each
factor-$R$ price increase into a factor-$2$ drop in $c_i$, so
$\max_{i\in S_e} c_i$ loses at least half its value while its maximizer remains
listed. A machine may be cheapest for many jobs at different times, so we fix
one price change at machine $j$, from prefix $F_h$ to $F_{h+1}$. Every job
charging that change chooses $j$ in the same comparison schedule on $F_h$, so
its load bound limits the total charge to this change. At the end we set every
transformed price $c_i$ to zero, so even a job whose prices never change has a
comparison to charge. Coupling $c_j$ with an exponential greedy weight lets
each factor-$R$ price increase offset only $O(1)$ units of load (rather than a
full replay height $O(\ln a)$). Taking logarithms at the root, the history size
enters the makespan only once:
\[
 O\!\left(\underbrace{\ln(1+a^2)}_{\text{size of one history}}
       +\underbrace{\frac{\ln(2m)}{a}}_{\text{full price range}}\right)
 =O(a).
\]

\paragraph{Smooth fractional schedules for unrelated machines.}
General unrelated machines bring two new difficulties: arbitrary eligible sets
(up to $m$ choices) and arbitrary processing times. The three-choice argument
relied on bounded degree both to keep backward histories small and to charge
price updates separately to each option. With unequal processing times, a
feasible schedule may assign arbitrarily many small jobs to one machine. We
therefore bound the total work assigned to each machine.

Assuming first that a valid budget $\OPT$ is known and normalizing processing
times by it (setting aside zero-time jobs), we replace the maximum of $(p_{ei}q_i)^{-1/a}$ by a smooth
approximation whose normalized gradient defines a fractional
schedule $x$. A drop in the transformed price
$c_i=q_i^{-1/a}$ carries a factor $p_{ei}^{-1/a}$.
Raising the greedy comparison to the power $1+1/a$
contributes a factor $p_{ei}^{1+1/a}$. The two powers
combine to give precisely $p_{ei}$, allowing us to charge
against the fractional load
$\sum_e p_{ei}x_{ei}$ on a common prefix. A job may now be eligible on all $m$ machines. Listing
all of them would make the backward search too large.
We use the fractional schedule to select a primary and
a list of $O(a^2)$ alternatives. The list provides one of two guarantees. Either it contains
enough distinct machines that one of them must be lightly
loaded in a small history, or it contains every machine
whose cost is within a factor $R$ of the minimum.
The latter guarantee allows us to apply the comparison
argument above. We obtain these alternatives by enlarging and capping
the intervals of the fractional assignment. The lengths
of the resulting intervals also determine when machine
prices should increase. Finally, to bound prices
under arbitrary degrees, we charge all options of a job jointly using an area
potential measuring the shortfall of its cost-threshold curve
(Section~\ref{sec:stabilize}).

\paragraph{The unknown horizon and deterministic rounding.}
Delaying the switch from early greedy only decreases the
harmonic sum for late proposals. We can therefore afford
to run early greedy for as long as its maximum load
remains small. In a valid phase with $n'$ remaining jobs, we show that,
with high probability, either no switch occurs or the
switching time $u$ exceeds $n'/R$. In the latter case,
rounding $u$ down to the nearest power of $R$ gives a
sample length $s$ satisfying
$
    n'/R^2<s\le n'$.
This interval contains at most two powers of $R$. We also use the order of the first $s$ jobs to generate
the offsets needed for rounding. The difficulty is that
this order can influence the switching time itself.
For each candidate sample length, we therefore establish
a single guarantee that holds simultaneously for every
late start $u\ge s$. Permuting the sample preserves all subsequent prefix
multisets. When the sample has sufficiently many distinct
orders, its rank gives each seed at most twice its uniform
probability, conditional on the unordered sample and the
ordered suffix. This allows us to transfer the simultaneous
guarantee from an independent uniform seed to the actual
algorithm. We handle short samples and samples with too few distinct
orders separately.

\paragraph{Organization.}
Sections~\ref{sec:unit} and~\ref{sec:warm} serve as a warm-up in the
unit-weight setting. Turning to general unrelated machines, Section~\ref{sec:dispatch} specifies the properties required of the prices
and lists, Section~\ref{sec:analysis} proves the load bound, and
Section~\ref{sec:prices} constructs them; Section~\ref{sec:seed} then
assembles the full online algorithm.
Appendices~\ref{app:upper}--\ref{app:negative} analyze unrestricted
fallback, while Appendix~\ref{app:prices} provides the
omitted proof for price stabilization. Appendices~\ref{app:seed} and~\ref{sec:time} give the
derandomization and implementation details.

\subsection{Related Work}

\paragraph{Scheduling in random order.}
Gupta and Singla~\cite{gs} survey the random-order model.
For identical machines, Albers and Janke~\cite{aj,aj2} exploited
random order to improve the deterministic competitive ratio,
obtaining $(1+\sqrt{13})/3+o(1)$ as $m\to\infty$ in~\cite{aj2}.
With restricted eligibility even unit jobs can force a growing ratio,
although the job count already determines the total work.
Molinaro~\cite{molinaro} obtained simultaneous adversarial and
random-order guarantees for $\ell_p$-norm load balancing. For makespan
the additive term can be large when a single job has size comparable
to $\OPT$. By restarting a potential-based algorithm halfway
through the input, Im et al.~\cite{im} obtained an
expected competitive ratio of $O(\log m/\log\log m)$
with no additive term. Our early and late greedy rules
use separate copies of a multiplicative potential in the spirit of
Aspnes et al.~\cite{aspnes}. We use the early jobs again to determine
the recommendations for the late jobs.

\paragraph{Graph balancing.}
Online graph balancing is closely related to the
classical two-choice process of Azar et al.~\cite{abku},
in which each ball samples two bins independently
and uniformly at random and is placed in the less
loaded one. Kenthapadi and Panigrahy~\cite{kp}
studied a graph variant in which each ball samples
a random edge and chooses between its endpoints. For independent uniform
edge samples from a known base graph, Bansal et
al.~\cite{bpss} obtain an $O(\log\log m)$ competitive
ratio. This bound is tight even for the complete graph. In the random-order model, the adversary fixes all
edge multiplicities. Im et al.~\cite{im} show that
even on trees, sending each edge to the less loaded
endpoint with random tie-breaking can incur makespan
$\Omega(\log m/\log\log m)$.

\paragraph{Fractional schedules and online prices.}
In offline scheduling on unrelated machines, Lenstra, Shmoys, and
Tardos~\cite{lst} round a fractional assignment to obtain a
$2$-approximation. Online, the fractional assignment can change after
every arrival. In random-order packing, Agrawal, Wang, and Ye~\cite{awy}
learn dual prices from earlier columns, while Kesselheim et al.~\cite{krtv}
compute tentative allocations from a scaled LP on the observed prefix.
Packing algorithms can discard infeasible proposals. Here every rejected
job still needs a machine, and the prices must also supply alternatives
for those jobs.

\paragraph{Randomness from arrivals.}
Borodin, Karavasilis, and Zhang~\cite{bkz} study how to extract a random
bit online to simulate algorithms that use little randomness.
We need a sequence of rounding offsets. Like the type-class construction
of Elias~\cite{elias}, our method uses the fact that words with fixed
multiplicities are equiprobable. The scheduling argument must also
handle samples with too few distinct words and a switch time that
depends on their order.

\section{From Graph Balancing to Restricted Lists}\label{sec:unit}

To isolate the role of the fallback list, we begin with unit-time jobs bearing
distinct identifiers, assuming both the horizon $n$ and an integer upper bound
$B\ge\OPT$ are known. These assumptions are confined to this section and the
next.

\subsection{The Prefix-Optimum Rule with Quotas}

Let $e_t$ be the job arriving at time $t$ and $F_t$ the unordered set of the
first $t$ jobs. Fix a solver that chooses an optimal integral schedule
as a function of $F_t$ alone. Write $\pi_t$ for the machine assigned
to $e_t$ by that schedule (the \emph{primary}) and $i_t=\sigma(e_t)$
for the machine that actually receives $e_t$. Take $a,R$
from~\eqref{eq:scale}, set $s=\lfloor n/R\rfloor$, and give each machine a
quota $K_0=500Ba$. Greedy breaks ties toward the smaller machine index.

Only accepted recommendations count against the quota. We therefore
record the load contributed by each rule separately. After $t$ arrivals,
the total load on machine $i$ is
\[
 L_i(t)=\EarlyLoad_i(t)+\PrimaryLoad_i(t)+\FallbackLoad_i(t),
\]
where the three terms count jobs assigned by early greedy, by accepting the
primary, and by greedy fallback, respectively. All counters start at zero.
We omit the time argument for current loads.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Early greedy.} For $t\le s$, choose $i\in S_{e_t}$ minimizing
$\EarlyLoad_i$, assign $e_t$ to $i$, and increment $\EarlyLoad_i$.
\item \emph{Follow the prefix optimum.} For $t>s$, if $\PrimaryLoad_{\pi_t}<K_0$,
assign $e_t$ to $\pi_t$ and increment $\PrimaryLoad_{\pi_t}$.
\item \emph{Late greedy (fallback).} Otherwise, choose $i$ minimizing
$\FallbackLoad_i$ over a list $C_t\subseteq S_{e_t}$, assign $e_t$ to $i$,
and increment $\FallbackLoad_i$.
\end{enumerate}

When fallback happens to select $i_t=\pi_t$, only $\FallbackLoad_{\pi_t}$
increases. We first analyze the natural \emph{full-set rule} $C_t=S_{e_t}$.

\begin{theorem}[Unrestricted fallback for unit jobs]\label{thm:unit}
For the full-set rule with any fixed prefix solver, with probability at least
$1-m^{-5}$ the makespan is
\[
 \begin{cases}
 O(Ba) & \text{if every job has at most two choices},\\
 O(Ba\ln(2a)) & \text{for arbitrary eligible sets}.
 \end{cases}
\]
Conversely, there exists a fixed lexicographic prefix solver such that, for all
sufficiently large $m$, some instances with $B=\OPT=1$ and exactly three
choices per job incur makespan $\Omega(a\ln(2a))$ with probability $1-o(1)$.
The corresponding bounds also hold in expectation.
\end{theorem}

\paragraph{Early loads and late recommendations.}
Fix an offline assignment $\sigma^*$ of makespan at most $B$. For early greedy,
track the potential $\Phi_t=\sum_i R^{\EarlyLoad_i(t)/B}$. Assigning $e_t$ increases
$\Phi$ by at most $(R^{1/B}-1)R^{\EarlyLoad_{\sigma^*(e_t)}(t-1)/B}$. Conditioned on
the first $t-1$ arrivals, at most $B$ of the $n-t+1$ remaining jobs are
assigned by $\sigma^*$ to any given machine. Since $B(R^{1/B}-1)\le R-1$,
iterating the conditional expectation gives
\[
 \E\Phi_s\le m\exp\!\left(\frac{(R-1)s}{n-s+1}\right)\le\ee m,
 \qquad
 \Pr[\max_i \EarlyLoad_i(s)>16Ba]\le\ee m\,2^{-16a^2}.
\]

Because late recommendations depend on the \emph{observed} prefix, we analyze
them by exposing the permutation \emph{backwards}. Just before $e_t$ is
revealed, the ordered suffix fixes $F_t$ and hence its prefix optimal schedule.
For any machine set $I$ determined by this suffix,
\begin{equation}\label{eq:unit-head}
 \Pr[\pi_t\in I\mid e_{t+1},\ldots,e_n]\le B|I|/t.
\end{equation}
Let $n_i$ be the total number of late recommendations to machine $i$ (accepted
or rejected). Since $\sum_{t>s}1/t\le 1+\ln R\le 2a$, for every fixed
set $I$,
\[
 \E\exp\!\left(\sum_{i\in I}n_i\right)
 \le\prod_{t>s}\left(1+\frac{(\ee-1)B|I|}{t}\right)
 \le \exp(4Ba|I|).
\]
Let $\mathcal R=\{i:n_i>K_0\}$ be the set of machines that reject
at least one recommendation. Applying Markov's inequality at
$\exp(K_0|I|)$ gives
\begin{equation}\label{eq:exhaust}
 \Pr[I\subseteq\mathcal R]\le\exp(-496Ba|I|),
\end{equation}
bounding joint rejections despite correlations among the counts. When $B>a$, a
union bound over singletons bounds the probability of any rejection by
$m\exp(-496Ba)$, so we assume $B\le a$ below.

\subsection{Two Choices and Directed Trails}\label{sec:pairs}

When each job has at most two choices, orient each edge toward its offline
machine $\sigma^*(e)$, giving a multigraph of indegree at most $B$. Suppose
some vertex $v$ reaches late greedy load $\ell\ge B+1$. Among the last $B+1$
late greedy jobs assigned to $v$, at least one job $e$ has $\sigma^*(e)=w\ne v$.
Just before $e$ arrived, $v$ had late greedy load at least $\ell-(B+1)$, so $w$
did as well, letting us continue tracing backwards from $w$ at that earlier
time.

Iterating this step, a late greedy load of $(B+1)h$ yields a directed trail of
$h$ edges in strictly decreasing arrival time. Because each edge from $v$ to
$w$ has primary $v$ or $w$, every edge of the trail touches $\mathcal R$. Along
the trail, each vertex has at most $B$ incoming edges and at most one more
outgoing than incoming edge, so at least $h/(2B+1)$ distinct vertices lie in
$\mathcal R$.

For $B\le a$, at most $mB^h$ trails exist (specify the terminal vertex and step
backwards along incoming edges). Setting $h=a$ and summing~\eqref{eq:exhaust}
over subsets of trail vertices of size at least $a/(2B+1)$ bounds the failure
probability by
\[
 mB^a 2^{a+1}\exp\!\left(-\frac{496Ba^2}{2B+1}\right)\le m^{-7}.
\]
Combined with the early load bound and the quota $K_0$, this proves the
two-choice bound of Theorem~\ref{thm:unit}.

\subsection{Three Choices and a Shared Primary}\label{sec:third}

The last counting step uses both endpoints of the edge. With a third
choice, a job on $\{r,u,h\}$ may be rejected at $h$, sent by late greedy
to $r$, and assigned offline to $u$. Neither $r$ nor $u$ need belong to
$\mathcal R$. The following example shows how to reuse the same rejecting
machine in many comparisons.

\par\noindent\begin{minipage}{\linewidth}
Consider five machines $r<u<v<w<h$, each at late greedy load $j$. Suppose $h$
has exhausted its quota and is the primary for the following three jobs,
in the order shown.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Job & Eligible machines & Late greedy & Offline assignment\\
\midrule
$e_1$ & $\{r,u,h\}$ & $r$ & $u$\\
$e_2$ & $\{v,w,h\}$ & $v$ & $w$\\
$e_3$ & $\{r,v,h\}$ & $h$ & $v$\\
\bottomrule
\end{tabular}
\end{center}
The first two jobs raise $r$ and $v$ to $j+1$, forcing the third job to raise
$h$ to $j+1$ as well. The three offline receivers are distinct, yet only one quota
is needed to reject all three jobs. The same lower bound holds if the
initial loads are at least $j$ and other jobs intervene. If either $r$ or
$v$ still has load $j$ at its step, it wins the tie. By the third step
both have load at least $j+1$, so $h$ must reach $j+1$ as well.
\end{minipage}\par\smallskip

For a block of depth $g$, first run four blocks of depth $g-1$ rooted at
$r,u,v,w$, disjoint except for the common primary $h$, and then run the three
jobs above. A block of depth zero consists of just $r$ and $h$, with no jobs. By induction, $4^g-1$ jobs raise
the root and $h$ by $g$ levels from a common starting level, using distinct
offline receivers. Appendix~\ref{app:lower} constructs an instance in which,
with high probability, this gain of $\Theta(\ln a)$ levels occurs in each
of $\Theta(a)$ successive windows under a fixed lexicographic prefix solver.
Whether another canonical solver avoids the loss remains open.

\paragraph{The cost of crossing price bands.}
The matching upper bound in Theorem~\ref{thm:unit} reveals both where the
extra $\ln(2a)$ factor comes from and how to eliminate it. Fix static prices
$q_i^{\mathrm{st}}\in[1,2m]$ computed from the \emph{entire} input
(Appendix~\ref{app:static}) and group the machines into $O(a)$ bands
$b_i=\lfloor\log_R q_i^{\mathrm{st}}\rfloor$. For each job $e$, let
$b_e=\min_{i\in S_e}b_i$ and let $S_e^{\mathrm{low}}$ consist of its eligible
machines in band $b_e$.

Suppose every job has at most three choices. Then every static list has size
less than $R$ and hence, by Appendix~\ref{app:static}, contains all the job's
options in its lowest band. If we replay any subsequence of rejected jobs from
zero, restricting each job to $S_e^{\mathrm{low}}$, then on the same
high-probability event the backward trace of any machine in any such replay has
fewer than $k_0=100a^2$ jobs. A machine can account for at most $4B$ units of
comparison load, so tracing back through $4B$ levels at least doubles the
number of jobs required. The replay height is therefore $H=O(B\ln(2a))$
(Appendix~\ref{sec:replay}). In the actual run, however, unrestricted greedy
may send a job to a machine $v$ in a higher band $b_v>b_e$. To pay for these
band-crossing assignments, the analysis subtracts a shift of $G=H+8B$ units of
load per band, writing $\widetilde L_i(t)=(\FallbackLoad_i(t)-Gb_i)_+$.
Set $j=G+1$ and consider only assignments
that increase the shifted load above $j$. Let
$
 X=\sum_i\bigl(\widetilde L_i(n)-j-H\bigr)_+$
be the total excess above level $j+H$, and let $C$ be the
number of band-crossing assignments among these steps. Replay the same-band assignments from zero. The replay
stays coordinatewise below the actual excess above $j$
and has height at most $H$. Thus every unit counted in
$X$ must be accounted for by a crossing assignment,
giving $X\le C$. On the other hand, whenever one of these assignments
sends a job $e$ to a higher band $b_v>b_e$, every
machine $i\in S_e^{\mathrm{low}}$ satisfies
$
 \widetilde L_i(t-1)
 \ge \widetilde L_v(t-1)+G
 \ge j+G$.
The static comparison schedule charges at most $4B$
units to each such machine, while each contributes
at least $G-H=8B$ units to $X$. Consequently,
$
    X\le C\le X/2$,
so $X=0$. Restoring the shift across $O(a)$ price bands gives
$O(Ba\ln(2a))$. The extra logarithmic factor arises
because the shift between consecutive bands must
accommodate an entire replay of height $H$.
Appendix~\ref{app:bandactual} gives the full argument,
including the case of larger eligible sets. To remove this loss, we restrict greedy at arrival
so that we can trace the actual assignments directly.

\subsection{Tracing the Actual Receiver}\label{sec:choices}

Suppose we have chosen a nonempty list $C_t\subseteq S_{e_t}$ for each job.
Why require greedy to use it? For a single assignment, greedy on the full
eligible set already gives the inequality
\[
 \min_{i\in S_{e_t}} \FallbackLoad_i(t-1)\le \min_{i\in C_t} \FallbackLoad_i(t-1).
\]
The difference appears when tracing a load backwards, where we start from
a machine and ask which jobs could have reached it.

Suppose $S_{e_t}=\{u,v,w\}$ and $C_t=\{u,v\}$ when current loads are $(2,2,1)$.
Full-set greedy assigns $e_t$ to $w$, so a backward trace from $w$ that checks
only lists containing $w$ misses this job. Adding $w$ to $C_t$ retrospectively
would make $C_t$ depend on earlier loads, which are unrevealed when we bound
probabilities in a backward exposure.

We therefore compute $C_t$ solely from the unordered prefix $F_t$ and the
current job $e_t$, and force late greedy to pick from $C_t$. Then for every
machine $w$,
\[
 \{\text{late greedy sends }e_t\text{ to }w\}
 \ \subseteq\ \{w\in C_t\}.
\]
Conditioned on the suffix, the probability on the right is the fraction
of jobs in $F_t$ that would list $w$ if they arrived last. We can bound this
fraction even though we do not yet know whether a job was rejected or where
greedy sent it.

Two extreme choices illustrate what the list must accomplish. Keeping
every eligible machine preserves all comparisons, but the center of a star
then occurs on every list. Keeping only $\pi_t$ limits each machine to $B$
lists on a fixed prefix, but every rejected recommendation is then carried
out anyway. If we knew $\sigma^*$, the list $\{\pi_t,\sigma^*(e_t)\}$ would
limit each machine to $2B$ lists and give us a single schedule
against which to compare all decisions. While prefix-determined prices will
control list membership in the next section, the deeper challenge is to
recover the power of a single comparison schedule even as those prices evolve.

\section{Restricting Fallback with Machine Prices}\label{sec:warm}

For unit jobs with at most three choices, we keep the prefix solver, the
quotas, and the three load counters of Section~\ref{sec:unit}. Only the list
used by late greedy changes. The price of a machine will depend on how often
the current prefix offers it as an alternative, even for jobs that were
assigned elsewhere.

\subsection{Dynamic Prices and Backup Lists}

On the star, a leaf has just one incident job. Once many jobs have arrived,
each of them should keep its leaf while most drop the center. Raising the
center's price achieves this without changing any past assignment.

Start all prices $q_i$ at $1$. For each job $e$ in the current prefix, let
$j_e$ be a cheapest eligible machine, breaking ties by index. We will raise
prices so that the map $e\mapsto j_e$ has low load. A job that lists only
its current cheapest machine for comparison could lose that comparison
after a single price increase. We therefore retain the set
\[
 \mathcal B_e=\{i\in S_e:q_i\le Rq_{j_e}\}.
\]
The factor $R$ tells us how long we can rely on this set. Since prices
never fall, an excluded machine cannot become cheapest until the minimum
price for $e$ grows by more than a factor of $R$.

A tie illustrates why we count two kinds of demand. If the center of
a star has the largest index and all prices are $1$, every edge chooses
its leaf as $j_e$, yet every backup set contains the center. We count
one unit at $j_e$ and $1/R$ at each member of $\mathcal B_e$, including
$j_e$ itself. If $i\in\mathcal B_e$, its discounted price $q_i/R$
is at most the cost of assigning $e$ to \emph{any} eligible machine,
allowing us to bound both kinds of demand using the same offline assignment.

On the current prefix, repeatedly double $q_i$ for the smallest $i$ satisfying
\begin{equation}\label{eq:warmupdate}
 \bigl|\{e:j_e=i\}\bigr|+\frac1R\bigl|\{e:i\in \mathcal B_e\}\bigr|>24B ,
\end{equation}
recomputing $j_e$ and $\mathcal B_e$ for the prefix after each doubling.
We call the prices \emph{stable} when no machine satisfies~\eqref{eq:warmupdate}.
First stabilize $F_s$, then restore stability after each arrival. We insert
every job, including those whose recommendations we accept, so quota decisions
never determine which rows enter the price test. Lemma~\ref{lem:warmprice}
shows that stabilization reaches the least stable price vector of these rows,
independently of their insertion order.

For $e=e_t$ at step $t>s$, use the stable prices of $F_t$ to fix the list
\[
 C_t=\mathcal B_{e_t}\cup\{\pi_t\}.
\]
If the recommendation is rejected, late greedy chooses
$i_t\in\arg\min_{i\in C_t}\FallbackLoad_i(t-1)$. The list $C_t$ and the
receiver $i_t$ are fixed at arrival. For $h\ge t$, write $j_e(h)$ for the
cheapest machine for $e$ at the stable prices of $F_h$. As prices rise,
both $j_e(h)$ and the set $\mathcal B_e$ used in~\eqref{eq:warmupdate} may change.

On the star with $B=1$, each leaf has only one incident job and stays at price
$1$. Once the prefix exceeds $24R$ jobs, the center's price must exceed $R$,
since otherwise every $\mathcal B_e$ would contain it. Thereafter only the primary can
place the center on a list, so at most one job in the prefix lists it if
queried as the last arrival.

\begin{lemma}\label{lem:warmprice}
The price update terminates with $\sum_i q_i\le 2m$, and the resulting
prices depend only on the unordered prefix. At stability, for each $i$,
at most $24B$ jobs have $j_e=i$, and at most $24BR+B$ jobs would list
$i$ if queried as the last arrival.
\end{lemma}
\begin{proof}
Consider any finite sequence of updates ending at prices $q_i^*$. When machine
$i$'s price doubles from $q$ to $2q$, charge $q$ to each job with $j_e=i$
and $q/R$ to each job with $i\in\mathcal B_e$. A job with $j_e=i$ pays both
charges. By~\eqref{eq:warmupdate}, the total charge exceeds $24Bq$.

Fix a job $e$ and one of its eligible machines. Every charge of the first kind
is at most $q^*_{\sigma^*(e)}$ (as the machine was cheapest), and every charge
of the second kind is also at most $q^*_{\sigma^*(e)}$ (by membership in
$\mathcal B_e$). Within each kind, successive charges at least double, so each eligible pair $(e,i)$ pays
at most $4q^*_{\sigma^*(e)}$ in total. Summing over the at most three eligible
machines of each job gives
\[
 24B\sum_i(q_i^*-1)\le 12\sum_e q^*_{\sigma^*(e)}
 \le 12B\sum_i q_i^*,
\]
hence $\sum_i q_i^*\le 2m$, proving termination.

With $q_i$ fixed, raising other prices preserves both $j_e=i$ and $i\in \mathcal B_e$
(as the minimum price can only rise), and insertions cannot lower the weighted
count. Compare our run against any stable vector of powers of two ($\ge 1$) for
the final prefix. Just before the first update that would exceed this vector,
the updated machine is already at its target price. Raising the other prices to
their targets and inserting any missing jobs would keep its weighted count
above $24B$, contradicting stability. The algorithm therefore converges to the
coordinatewise-least stable vector. At stability the two counts are at most
$24B$ and $24BR$, and at most $B$ additional lists contain $i$ as the primary.
\end{proof}

\subsection{Tracing the Backward History of a Machine}\label{sec:unithist}

Fix an execution and a root machine $r$. To explain its final fallback
load we need every rejected job sent to $r$, and for each such job we also
need the loads of its alternatives just before the assignment. This gives
a backward scan. Mark $r$ with deadline $n$. Whenever a rejected job at
time $t$ was sent to a marked machine, \emph{keep} the job and mark every
new machine on $C_t$ with deadline $t-1$. A machine's first mark in the
scan gives the latest time at which we need its load.

A backward exposure cannot tell which jobs are kept, since their
receivers depend on earlier loads, but it can detect a necessary condition:
each kept list contains the root or meets a list already kept in the
scan. The lemma below also applies to the static lists of
Appendix~\ref{app:upper}. For a fixed input we allow any lists
$\widehat C_t$ determined by the ordered suffix and the occurrence at $t$.

\begin{lemma}[Connected rejections]\label{lem:unit-history}
Let $B\le a$. Suppose the lists $\widehat C_t$ contain $\pi_t$, have size at most $2R$,
and satisfy
\[
 \Pr[i\in \widehat C_t\mid e_{t+1},\ldots,e_n]\le 32BR^2/t
\]
for every machine $i$. Then with probability at least $1-m^{-7}$, there is no
root $r$ and sequence of $k_0=100a^2$ rejections in decreasing time such that
each list intersects $\{r\}$ or an earlier list in the sequence.
\end{lemma}

To see the two estimates behind the lemma, fix a candidate subsequence
in the exposed suffix, and let $V$ consist of its listed machines and the
root. By a union bound, the next list meets $V$ with probability at most
$32BR^2|V|/t$. This alone is too weak, but a rejection at a new primary also
requires $K_0$ earlier recommendations to it, each subject
to~\eqref{eq:unit-head}. Appendix~\ref{app:history} sums over possible
positions of these recommendations without conditioning on the rejection.

Suppose for now that $B\le a$. For $\widehat C_t=C_t$, we have
$|C_t|\le 3\le 2R$, and Lemma~\ref{lem:warmprice} bounds the conditional
probability of listing any machine fixed by the suffix by $(24BR+B)/t$.
Because every kept job meets an earlier list or the root at its receiver, on
the event of Lemma~\ref{lem:unit-history} fewer than $k_0$ jobs are kept and
marked machines form a set $\mathcal M_r$ of size $m_r\le 1+3k_0$.
Fix such an outcome for the rest of this section.

\subsection{Charging Greedy Decisions to Price Changes}\label{sec:halving}

For $B=1$, knowing that fewer than $100a^2$ jobs contribute to the history
still leaves us a factor of order $a$ short. To see what greedy can give us,
first suppose we could choose one comparison machine in each kept job's
list, using each machine at most $24B$ times in total.

Write $\bar L_j(h)$ for the fallback load on $j$ through the earlier of
time $h$ and its deadline. Set $\theta=1/200$ and
$S(h)=\sum_{j\in\mathcal M_r}\exp(\theta\bar L_j(h)/B)$. Only kept jobs raise
these truncated loads. A kept job sent to $i$ at time $t$ increases $S$ by
$(\ee^{\theta/B}-1)\exp(\theta\FallbackLoad_i(t-1)/B)$. By greedy, its
receiver had load at most the final truncated load of the comparison
machine, since the latter has deadline at least $t-1$. Summing over the kept jobs would give
\[
 S(n)-m_r\le 24B(\ee^{\theta/B}-1)S(n)\le S(n)/2.
\]
Since the root has deadline $n$, this would give
$\FallbackLoad_r(n)\le (B/\theta)\ln(2m_r)$.

On each fixed prefix $F_h$, Lemma~\ref{lem:warmprice} gives a schedule
$e\mapsto j_e(h)$ of load at most $24B$. Choosing $j_e(t)$ for each $e=e_t$
mixes prefixes, so the $24B$ bound says nothing about how many jobs
choose the same machine at their respective arrivals; choosing $j_e(n)$
for every job would restore the bound, but $j_e(n)$ may have been absent
from $C_t$. We use the freedom to compare with \emph{any} member of
$C_t$ to divide each comparison among several prefixes, allowing us
to apply the bound $24B$ separately at each price change.

\paragraph{Following the minimum price.}
Take a kept job $e=e_t$ sent to $i$. As long as its minimum price has risen
by less than a factor of $R$, the current cheapest machine $j_e(h)$ belongs
to $C_t$. We want a quantity that loses a constant fraction of its value
over this range while keeping its total range controlled over $q_j\in[1,2m]$.
Since $R=2^a$, taking the inverse $a$-th root maps every factor-$R$ price
increase to a factor-$2$ drop and maps $[1,2m]$ into $[(2m)^{-1/a},1]$.
For the stable prices on $F_h$, write
\[
 c_j(h)=2^{-\log_R q_j(h)}=q_j(h)^{-1/a},\qquad
 V_e(h)=\max_{j\in S_e}c_j(h).
\]
The maximum is attained at $j_e(h)$. Set $c_j(n+1)=0$ for every machine
to account for any remaining value at the last prefix; this terminal
drop is only for the analysis, so that a job whose prices stay
constant can charge its entire comparison to $F_n$.

While $V_e(h)>V_e(t)/2$, we have $j=j_e(h)\in C_t$. Even if another machine
becomes cheapest at step $h+1$, $V_e(h+1)\ge c_j(h+1)$, so
\[
 V_e(h)-V_e(h+1)\le c_j(h)-c_j(h+1).
\]
For example, if the arrival prices are $(1,2,2R)$ and the first rises
to $4$, then $V_e$ drops from $1$ to $2^{-1/a}$; we charge the drop to the
first machine and continue with the second, which is also on $C_t$. Sum through
the first step at which $V_e\le V_e(t)/2$. Adding any later nonnegative
terms from listed maximizers gives, for $\Delta c_j(h)=c_j(h)-c_j(h+1)$,
\begin{equation}\label{eq:warmhalf}
 \frac{V_e(t)}2\le
 \sum_{h=t}^n\ \sum_{\substack{j\in C_t\\ j=j_e(h)}}\Delta c_j(h).
\end{equation}

\paragraph{Coupling price and load.}
We can now repeat the exponential comparison above. Loads stop at their
deadlines, while prices continue to evolve on the entire input. Every machine
on $C_t$ was available to greedy and has deadline at least $t-1$, so
\[
 \FallbackLoad_i(t-1)\le \bar L_j(h) \qquad (j\in C_t,\ h\ge t-1).
\]
Multiply~\eqref{eq:warmhalf} by $\exp(\theta\FallbackLoad_i(t-1)/B)$.
On the right we may increase the exponent by using $\bar L_j(h)$ in place
of $\FallbackLoad_i(t-1)$. The resulting factor
$\exp(\theta\bar L_j(h)/B)\Delta c_j(h)$ is exactly the decrease, at fixed
load, in the potential
\begin{equation}\label{eq:unit-potential}
 T_j(h)=c_j(h)\exp(\theta\bar L_j(h)/B),\qquad \theta=1/200.
\end{equation}
Writing $T_i^-(t)$ for its value just before assigning $e_t$ (after updating
prices) and using $c_i(t)\le V_e(t)$, we get
\begin{equation}\label{eq:warmpay}
 T_i^-(t)\le 2\sum_{h=t}^n\ \sum_{\substack{j\in C_t\\j=j_e(h)}}
       \exp(\theta\bar L_j(h)/B)\Delta c_j(h).
\end{equation}

\paragraph{One prefix per price change.}
Sum~\eqref{eq:warmpay} over kept jobs and group terms on the right by
$(j,h)$. Every job charging the drop at $j$ after $F_h$ arrived by time
$h$ and has $j_e(h)=j$. Lemma~\ref{lem:warmprice} gives
\[
 \sum_{e\in F_h}\ind_{\{j_e(h)=j\}}\le 24B.
\]
Thus at most $24B$ jobs charge this drop, regardless of how many other
prefixes chose $j$ for those jobs.

Initialize all $m_r$ marked potentials at $1$ before the first price update. At
each step, update prices first (at fixed loads) and loads second (at fixed
prices). Let $\Delta^+$ be the sum of all upward jumps in these potentials.
Since every potential ends at $0$, the total downward drop is $m_r+\Delta^+$.
Only kept jobs raise truncated loads, each multiplying its receiver's potential
by $\ee^{\theta/B}$. Summing~\eqref{eq:warmpay} over kept jobs with receivers
$i_t$ gives
\[
 \Delta^+=(\ee^{\theta/B}-1)\sum_{\text{kept }t}T_{i_t}^-(t)
 \le 48B(\ee^{\theta/B}-1)(m_r+\Delta^+).
\]
As $48B(\ee^{\theta/B}-1)\le 48(\ee^\theta-1)<1/2$, we obtain
$\Delta^+\le m_r$.

\paragraph{Why the $\ln a$ factor disappears.}
Taking logarithms in~\eqref{eq:unit-potential} gives, for $h\le n$,
\begin{equation}\label{eq:adjusted}
 \frac{B}{\theta}\ln T_j(h)
 =\bar L_j(h)-\frac{B\ln 2}{\theta}\log_R q_j(h).
\end{equation}
In Section~\ref{sec:third} we subtracted $G=H+8B$ for each band, enough
to cover an entire replay of height $H$. Here the same factor-$R$ increase
in price offsets only $B\ln 2/\theta=O(B)$ units of load, and this shift
enters only the analysis---the algorithm always compares actual
fallback loads on $C_t$.

At the root, $\bar L_r(n)=\FallbackLoad_r(n)$, $T_r(n)\le 1+\Delta^+\le 1+m_r$, and
$q_r(n)\le 2m$. Hence
\begin{equation}\label{eq:warmend}
 \FallbackLoad_r(n)\le\frac B\theta
 \left(\underbrace{\ln(1+m_r)}_{\text{one history}}
       +\underbrace{\frac{\ln(2m)}a}_{\text{entire price range}}\right)
 =O(Ba),
\end{equation}
where $\ln k_0$ enters only once since $m_r\le 1+3k_0$.

\begin{proposition}\label{prop:unit}
For unit jobs with at most three choices, the restricted rule above achieves
makespan $O(Ba)$ in expectation and with probability at least $1-m^{-5}$, for
every fixed prefix solver.
\end{proposition}
\begin{proof}
For $B\le a$, combine~\eqref{eq:warmend} with Lemma~\ref{lem:unit-history}, the
early load bound, and the quota. For $B>a$, \eqref{eq:exhaust} rules out
rejections with high probability. For the expectation, use $\Makespan\le n\le mB$ on the failure event.
\end{proof}

\section{The Algorithm for Unrelated Machines}\label{sec:dispatch}

We now drop the simplifying assumptions of Sections~\ref{sec:unit}--\ref{sec:warm}---unit
processing times, bounded degree, and distinct identifiers---and build the
general algorithm. The proof of Proposition~\ref{prop:unit} used the bound of
three choices twice: in Lemma~\ref{lem:warmprice} to charge a job separately
for each option, and in the backward scan to limit the number of new machines
marked per step. With arbitrary eligible sets, either step could cost a factor
of $m$, so we instead distribute one unit of comparison mass among a job's
machines and restrict greedy to a short list of them.

Processing times introduce a separate difficulty. In Section~\ref{sec:halving}
we bounded the number of jobs charging a price change, whereas a feasible
schedule can place arbitrarily many small jobs on a machine, so we can bound
only their total processing time there. We will see how the greedy comparison
supplies precisely this weight.

\paragraph{One phase.}
A phase starts with a budget $B>0$ and fresh counters. Number its jobs
from the start of the phase, and let $n'$ be the number of remaining jobs
when it starts. Call the phase \emph{valid} if these $n'$ jobs admit a
schedule $\sigma^*$ of makespan at most $B$. We first analyze a valid
phase with $n'$ known; Section~\ref{sec:seed} shows how to dispense with
both the horizon and a valid initial budget.

Within a phase write $S_e^{\mathrm{orig}}$ for the original eligible
set, $p_{ei}=P_{ei}/B$ for scaled processing times, and
$S_e=\{i\in S_e^{\mathrm{orig}}:p_{ei}\le1\}$ for the retained options. In a valid phase
$\sigma^*$ uses only retained options and has scaled makespan at most $1$.
We break ties among machines by increasing index.

A \emph{zero job} has an option of processing time $0$. We always
assign it to the first such machine (as we may assume $\sigma^*$ does). It
keeps its arrival position in the phase, contributes no load or demand, and
triggers no price update. We call a job \emph{positive} if its minimum original processing time is positive.

\subsection{From the Cheapest Machine to a Fractional Schedule}\label{sec:smooth}

Fix a positive job $e$. The cost of assigning it to $i$ at price $q_i$ per
unit of work is $w_i=p_{ei}q_i$. Write $v_i=w_i^{-1/a}$, so a cheapest
machine maximizes $v_i$. Recall the step in Section~\ref{sec:halving} that
allowed a comparison to move from one machine to another: if $v$ falls
to $v'\le v$ and $j$ maximizes $v_i$, then
$\max_i v_i-\max_i v'_i\le v_j-v'_j$.

To share a comparison among several machines we need a weighted version
of this inequality whose weights sum to roughly one and concentrate
on machines of low cost. The gradient of a smooth approximation to the
maximum gives precisely such weights.

For $\gamma>0$, let $\Psi(v)=\|v\|_{\gamma+1}$ and $\kappa=m^{1/(\gamma+1)}$, so
$\max_i v_i\le\Psi(v)\le \kappa\max_i v_i$. By convexity of $\Psi$,
\begin{equation}\label{eq:gradient}
 \Psi(v)-\Psi(v')\le\sum_{i\in S_e}\partial_i \Psi(v)(v_i-v'_i),
 \qquad
 \partial_i \Psi(v)=\left(\frac{v_i}{\Psi(v)}\right)^\gamma .
\end{equation}
The partial derivatives are nonnegative and sum to a value in $[1,\kappa]$ (the
lower bound holds since $\|v/\Psi(v)\|_{\gamma+1}=1$ with entries in $[0,1]$,
and the upper bound by H\"older's inequality). Normalizing them yields a
fractional assignment while losing at most a factor $\kappa$ in~\eqref{eq:gradient}.

A machine costing twice the minimum has derivative $2^{-\gamma/a}$ times the
largest derivative. Setting $\gamma=a\nu$ converts $v_i^\gamma=(p_{ei}q_i)^{-\gamma/a}$
cleanly into $(p_{ei}q_i)^{-\nu}$, while choosing $\nu=a^2\ge\log_2(2m)$
ensures $m2^{-\nu}\le 1/2$ and $\kappa\le\sqrt 2$, yielding the fractional schedule
\begin{equation}\label{eq:soft}
 x_{ei}=\frac{\partial_i\Psi(v)}{\sum_{j\in S_e}\partial_j\Psi(v)}
       =\frac{v_i^{a\nu}}{\sum_{j\in S_e}v_j^{a\nu}}
       =\frac{(p_{ei}q_i)^{-\nu}}{\sum_{j\in S_e}(p_{ej}q_j)^{-\nu}} .
\end{equation}
Options costing at least twice the minimum carry total mass at most
$m2^{-\nu}\le 1/2$. These fractions~\eqref{eq:soft} serve both as an
inexpensive replacement for an exact prefix optimum and as the weights
apportioning each comparison across price changes. The next subsection explains how to use the prefix
schedule and a rounding offset to select a small set
of alternatives for the arriving job.

\subsection{What the Prices and Lists Must Guarantee}\label{sec:prefix}

For a short list we retain every machine within a factor $R$ of the
minimum cost, so that any omitted coordinate $v_i$ starts below half the maximum.
Freezing those coordinates still leaves a constant fraction of the norm
to decrease along listed coordinates (Section~\ref{sec:loss}), while if there
are too many cheap machines, we will have a simpler comparison available.

Write $F_t$ for the multiset of the first $t$ jobs in the phase. With $a,R$
from~\eqref{eq:scale}, set
\begin{equation}\label{eq:parameters}
 \nu=a^2,\qquad d=a^2+1,\qquad D=128,\qquad
 K=4096a,\qquad \lambda=1/4096 ,
\end{equation}
so $\lambda K=a$. We allow a quota of $2K$ per machine. The choice of $d$
comes from the size of a backward history: with high probability, after
setting aside at most one unit of very small assignments per machine,
at most $k=a^2K$ jobs remain in the history. If $d$ machines in a kept
job's list each had more than $K$ units of this remaining work, the history
would contain more than $dK>k$ jobs, since each job has size at most one.
Thus a list of size at least $d$ already offers a machine of load at most
$K+1$, so we can stop at $d$ alternatives and include the primary as well. Long and short lists play complementary roles.
In a small history, a long list guarantees that greedy
can find a lightly loaded machine. A short list allows
us to compare greedy's choice with the schedules
computed on later prefixes.

For a positive job $e$, lay out half-open intervals of lengths $x_{ei}$ in
machine order on $[0,1)$. An offset $U\in[0,1)$ selects the primary
$\pi(e,U)$ whose interval contains it, and we use the same offset to build
a list $C(e,U)$ containing this primary. We first take the offsets as given;
Section~\ref{sec:seed} explains how to obtain them from the arrival order. For a zero job, set $\pi(e,U)=\bot$ and $C(e,U)=\varnothing$, and by
convention all fraction, work, and indicator terms for $(e,i)$ vanish
whenever $e$ is a zero job or $i\notin S_e$.

\begin{lemma}[Prefix schedules and lists]\label{lem:interface}
In a valid phase, prices are determined by the unordered prefix, start at $1$,
never decrease under insertions, and satisfy $\sum_i q_i\le 2m$ throughout.
Query answers depend only on the prefix multiset, the queried record, and its
offset. They satisfy the following bounds at every prefix.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Comparison schedule.} For each machine $i$,
$\sum_{e\in F_t}p_{ei}x_{ei}\le D$.
\item \emph{Alternatives.} For every offset and every positive job $e$,
$\pi(e,U)\in C(e,U)\subseteq S_e$ and $|C(e,U)|\le d+1$. Moreover, if
$|C(e,U)|<d$, then $C(e,U)$ contains every $i\in S_e$ with
$p_{ei}q_i\le R\min_{j\in S_e}p_{ej}q_j$.
\item \emph{Work offered to a machine.} For $U$ uniform on
$\mathcal U_Q=\{0,1/Q,\ldots,(Q-1)/Q\}$ with integer $Q>n'$,
\begin{equation}\label{eq:inc}
 \sum_{e\in F_t}p_{ei}\Pr[\pi(e,U)=i]\le D_{\mathrm{P}}:=2D,\qquad
 \sum_{e\in F_t}p_{ei}\Pr[i\in C(e,U)]\le D_{\mathrm{list}}:=4DRd .
\end{equation}
\end{enumerate}
\end{lemma}

We will use these properties in reverse order: part~(iii) bounds
the work that a backward search can encounter, part~(ii) determines
which comparisons it can use, and part~(i) pays for these comparisons
on a common prefix. Section~\ref{sec:prices} proves the lemma.

A fast machine may receive few primary proposals and still attract jobs
rejected at many other machines. Even with our price-based primary rule,
replacing only the fallback step by greedy on all retained options can lead to
makespan $\Omega(\log m/\log\log m)$ when the optimum is one
(Proposition~\ref{prop:obstruction} in Appendix~\ref{app:negative}). The second
inequality in~\eqref{eq:inc} bounds the expected work offered to a machine
through list membership. When the total incident work at each machine is at
most $D_{\mathrm{list}}$, even the full lists satisfy this bound. Our primary
rule gives the first inequality (Section~\ref{sec:incidence}), so unrestricted
fallback suffices in this case (Appendix~\ref{app:full}).

\subsection{The Online Phase Algorithm}\label{sec:greedy-rule}

Take $s=\lfloor n'/R\rfloor$ and suppose an offset $U_t$ is given for each
$t>s$. For a positive job, the query $(F_t,e_t,U_t)$ returns the primary
$\pi_t$ and the list $C_t$. As in the unit case, we keep separate loads
$\EarlyLoad,\PrimaryLoad,\FallbackLoad$ for early greedy, accepted proposals,
and fallback. In a phase these counters record scaled processing times and
start at zero.

\paragraph{Greedy with unequal processing times.}
For unit jobs and $\theta>0$, a least loaded machine minimizes the increase
in $\sum_i(1+\theta)^{L_i}$. If machine $i$ has weight $\omega_i$, a unit
job increases it by $\theta\omega_i$. For a processing time $p\in[0,1]$,
we take the corresponding fraction of this increase, $\theta p\omega_i$,
which keeps the comparison linear in the processing time and avoids
exponentiation in the algorithm.

Each greedy load vector $L$ has its own weights, initialized to $1$
when $L$ is set to zero. Given $\theta>0$ and a list $C$, the rule
$\Gr(\theta,L,C)$ assigns $e$ and updates the chosen machine as follows.
\[
 i\in\arg\min_{j\in C}p_{ej}\omega_j,\qquad
 \sigma(e)\gets i,\qquad L_i\gets L_i+p_{ei},\qquad
 \omega_i\gets(1+\theta p_{ei})\omega_i .
\]
This rule minimizes the increase in $\sum_j\omega_j$ exactly. We use
$\theta=R-1$ for early greedy and $\theta=\lambda$ for fallback.
Prices reflect all jobs in the prefix and determine which alternatives
greedy sees, whereas the fallback weights reflect only jobs sent by fallback.

Two jobs of size $1/2$ multiply a weight by $(1+\theta/2)^2$, more
than the factor $1+\theta$ for a single unit job. For any division
of the load into jobs, we have
\[
 (1+\theta)^{L_i}\le\omega_i\le\exp(\theta L_i).
\]
By concavity of $\ln$, $(1+\theta)^p\le1+\theta p$ for $0\le p\le1$, and
$1+\theta p\le\exp(\theta p)$. Multiplying over the assignments to $i$
made by this rule gives the two bounds.

\begin{center}
\begin{minipage}{\linewidth}
\hrule\smallskip
\noindent\hypertarget{alg:phase}{\textbf{Algorithm 1}}\quad One phase with a fixed sample and supplied offsets
\smallskip\hrule\smallskip
\begin{enumerate}[label=\arabic*.,leftmargin=1.7em]
\item Start with zero loads and unit weights.
      As the first $s$ jobs arrive, assign each zero job to its first zero-time machine
      and each positive job by $\Gr(R-1,\EarlyLoad,S_e)$.
\item Initialize prices at $1$ and stabilize the positive jobs in $F_s$
      as specified in Section~\ref{sec:stabilize}.
\item For each $t>s$, add $e=e_t$ to the prefix. If $e$ is a zero job,
      assign it to its first zero-time machine and continue to the next
      arrival. Otherwise, restore stability on $F_t$ and query
      $(F_t,e_t,U_t)$ at the resulting prices to get $(\pi_t,C_t)$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
 \item If $p_{e,\pi_t}\le 1/a$ or $\PrimaryLoad_{\pi_t}+p_{e,\pi_t}\le 2K$,
       assign $e$ to $\pi_t$ and add $p_{e,\pi_t}$ to $\PrimaryLoad_{\pi_t}$.
 \item Otherwise, assign $e$ using $\Gr(\lambda,\FallbackLoad,C_t)$.
\end{enumerate}
\end{enumerate}
\smallskip\hrule
\end{minipage}
\end{center}

A proposal for a positive job $e_t$ is \emph{large} if $p_{e_t,\pi_t}>1/a$ and
\emph{small} otherwise. We accept all small proposals and bound their total
work directly; each rejection then concerns a large proposal, so a work bound on
large proposals also bounds the number of rejections. The late load on
machine $i$ is $\PrimaryLoad_i+\FallbackLoad_i$. Since $p_{e_t,\pi_t}\le 1$, a rejection
implies $\PrimaryLoad_{\pi_t}>2K-1$ before the assignment. Even when
$i_t=\pi_t$, the rejected job contributes only to the fallback load
and its associated weight.

\section{Competitive Analysis of a Valid Phase}\label{sec:analysis}

The proof separates what the permutation gives us from what greedy gives
us. In Sections~\ref{sec:hist}--\ref{sec:count} we bound the history for
\emph{every} way of assigning rejected jobs to listed machines; this
uniformity is essential because, when we expose a list backwards, the loads
that determined the actual assignment are still unknown. Once we have a
small history, the rest of the argument is deterministic: we use greedy
first on long lists (Section~\ref{sec:greedy}) and then on short lists
(Sections~\ref{sec:loss} and~\ref{sec:potential}).

\subsection{Early Greedy and the Simultaneous Late Guarantee}\label{sec:late}

Let $\Phi_t$ be the sum of the early weights after $t$ arrivals.
For a positive job $e=e_t$, comparison with its offline machine gives
\[
 \Phi_t-\Phi_{t-1}=(R-1)\min_{i\in S_e}p_{ei}\omega_i
     \le(R-1)p_{e,\sigma^*(e)}\omega_{\sigma^*(e)} .
\]
A zero job leaves the sum unchanged.
Conditioned on the first $t-1$ arrivals, $e_t$ is uniform among the $n'-t+1$
remaining occurrences, whose total offline work on each machine is at most $1$.
Therefore
\[
 \E[\Phi_t\mid e_1,\ldots,e_{t-1}]
 \le \left(1+\frac{R-1}{n'-t+1}\right)\Phi_{t-1}.
\]
Since $Rs\le n'$, iteration gives the expectation bound below. Whenever
an early load exceeds $32a$, the corresponding weight exceeds
$R^{32a}=2^{32a^2}$ by Section~\ref{sec:greedy-rule}. Thus by Markov's inequality,
\begin{equation}\label{eq:early}
 \E\Phi_s\le m\exp\!\left(\frac{(R-1)s}{n'-s+1}\right)\le\ee m,
 \qquad
 \Pr[\max_i \EarlyLoad_i(s)>32a]\le\ee m\,2^{-32a^2}.
\end{equation}

For the late analysis, fix a sample length $s$ and allow early greedy
to run through any position $u\ge s$. In Section~\ref{sec:seed}, the
order of the first $s$ jobs can influence both the offsets and the
stopping time $u$, so a bound for each fixed $u$ would leave open the
possibility that the algorithm selects a bad start. We therefore prove a bound
that holds \emph{simultaneously} for all starts.

For each $u$, stabilize prices on $F_u$, set
$\PrimaryLoad=\FallbackLoad=0$, and initialize the fallback weights
to one. Run step~3 of \hyperlink{alg:phase}{Algorithm~1} on positions
$t>u$, giving all runs the same offsets at shared positions. Two runs may make different assignments at a
shared position $t$, but they see the same $(\pi_t,C_t)$ there by
Lemma~\ref{lem:interface}.

We will bound the number of large proposals to one machine by $b=aK$
and the number of distinct rejecting primaries in one history by $a$.
The product $k=ab=a^2K$ has a second use: our probability bound is a sum
of expectations, each involving at most $k$ offsets, so we can use
$k$-wise independence, which takes a short seed.

\begin{proposition}[Simultaneous bound for all late starts]\label{prop:late}
In a valid phase, fix $s$ with $\sum_{t=s+1}^{n'} 1/t\le 2a$ and an integer $Q>n'$.
Suppose the offsets after $s$ are uniform on $\mathcal U_Q$, $k$-wise
independent, and independent of the permutation. Then with probability at least
$1-\delta_m$, where
\[
 \delta_m=m\bigl(\ee^{-b}+\ee^{-1021a^2}\bigr),
\]
every start $u\in\{s,\ldots,n'\}$ satisfies $\PrimaryLoad_i\le 3K$ and $\FallbackLoad_i\le 8K$ on every
machine $i$.
\end{proposition}

Notice that for $s=\lfloor n'/R\rfloor>0$,
$\sum_{t>s}1/t\le\ln(n'/s)\le\ln(2R)\le 2a$, while for $s=0<n'$,
$\sum_{t=1}^{n'} 1/t\le 1+\ln R\le 2a$.

\subsection{Tracing a Machine's Fallback History}\label{sec:hist}

A rejected job is large at its primary $\pi_t$, but it can be arbitrarily
small at its receiver. For instance, a job of size $1$ at the primary could
take only $1/k^2$ units of time on the machine chosen by greedy, so the
bound~\eqref{eq:inc} on listed work cannot by itself bound the number of
such jobs. Set $\epsilon=1/k$ and call a fallback assignment \emph{tiny}
if its size at the receiver is at most $\epsilon$. We count its load in
$\FallbackLoad$, but omit it from the trace and bound the total tiny
work separately.

Fix a late start $u$ and a root machine $r$. Mark $r$ at time $n'$ and scan
positions $n',n'-1,\ldots,u+1$ backwards. We \emph{keep} a non-tiny fallback
job whenever its receiver is already marked, and upon keeping it we mark all
unmarked machines on $C_t$. A machine first marked at time $t$ receives
\emph{deadline} $t-1$ (the time at which its load entered the greedy
comparison). The root $r$ has deadline $n'$. The kept jobs on each marked machine are
thus precisely its non-tiny fallback assignments through its deadline
(Figure~\ref{fig:trace}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.04cm,y=.66cm,>=Latex,font=\small]
\foreach \y/\name/\stop in {2/r/10.15,1/j/8.36,0/h/3.56}{
  \node[left] at (.25,\y) {$\name$};
  \draw[black!27,thin] (.45,\y)--(10.15,\y);
  \draw[navy,line width=1.3pt] (.45,\y)--(\stop,\y);
  \draw[navy,line width=1pt] (\stop,\y-.14)--(\stop,\y+.14);
}
\foreach \x/\t in {1.6/1,4.05/2,6.4/3,8.85/4}{
  \draw[black!20,densely dotted] (\x,2.38)--(\x,-.25);
  \node[below] at (\x,-.21) {$t_{\t}$};
}
\draw[teal,thick,->] (8.85,1.97)--(8.36,1.06);
\draw[teal,thick,->] (4.05,.97)--(3.56,.06);
\foreach \x/\y in {1.6/0,4.05/1,8.85/2}{
 \fill[navy] (\x,\y) circle (2.8pt);}
\draw[black!50,line width=.9pt,fill=white] (6.4,0) circle (2.8pt);
\draw[->,thin] (.45,2.91)--(10.15,2.91) node[right] {time};
\node[above,font=\footnotesize] at (8.85,2.07) {$\pi_{t_4}=j$};
\node[above,font=\footnotesize] at (4.05,1.07) {$\pi_{t_2}=j$};
\node[above,font=\footnotesize] at (1.6,.07) {$\pi_{t_1}=h$};
\end{tikzpicture}
\caption{Read from right to left. At $t_4$, the job lands on $r$ with primary
$j$ (so $j\in C_{t_4}$), marking $j$ with deadline $t_4-1$. At $t_2$, a kept
job on $j$ lists $h$, marking $h$ with deadline $t_2-1$. The job at
$t_3$ arrived after $h$'s deadline and is not kept. Filled dots denote kept jobs.
Notice that $t_2$ repeats primary $j$ while introducing $h$ for $t_1$.}
\label{fig:trace}
\end{figure}

Let $J_r$ be the set of kept positions and $I_r=\{\pi_t:t\in J_r\}$ the set
of their primaries.

\begin{lemma}[Small histories]\label{lem:hist}
Under the hypotheses of Proposition~\ref{prop:late}, with probability at least
$1-\delta_m$ we have
\[
 \PrimaryLoad_r\le 3K,\qquad
 \text{tiny fallback load on }r\le 1,\qquad
 |I_r|<a,\qquad |J_r|\le k
\]
simultaneously for every start $u\ge s$, every root $r$, and every way of
assigning fallback jobs to machines on their lists.
\end{lemma}

\subsection{Bounding Proposals to a Single Machine}\label{sec:reverse}

We consider every proposal after $s$, even those preceding the
actual start of the late run. For the reverse exposure, first take
fully independent uniform offsets; since conditioning on the entire suffix
could destroy $k$-wise independence, we transfer only the resulting
\emph{unconditional} moment bounds. Each moment we use is
a sum over fixed sets of at most $k$ positions. Given the permutation,
the term for such a set depends only on its own offsets, by
Lemma~\ref{lem:interface}, so its expectation is unchanged under
$k$-wise independence.

Expose the ordered suffix of labeled occurrences strictly after $t$ together
with their offsets. This fixes $F_t$ by subtraction and leaves $e_t$ uniform
over its $t$ occurrences, independent of $U_t$. Since prices on $F_t$ depend
only on the multiset (Lemma~\ref{lem:interface}), writing $\E_t$ for
expectation conditioned on this suffix, \eqref{eq:inc} gives
\begin{equation}\label{eq:reverse}
 \E_t[p_{e_t i}\ind_{\{\pi_t=i\}}]\le D_{\mathrm{P}}/t,\qquad
 \E_t[p_{e_t i}\ind_{\{i\in C_t\}}]\le D_{\mathrm{list}}/t .
\end{equation}

We cannot condition on which proposals were accepted. Instead, we bound
sums over fixed sets of positions, and only after the run do we use the
quota decisions to identify a set witnessing failure. The following
inequality lets us work with small sets. For $z_t\in[0,1]$ and an integer
$h\ge 1$,
\begin{equation}\label{eq:esym}
 \sum_t z_t\ge h
 \quad\Longrightarrow\quad
 \sum_{|J|=h}\;\prod_{t\in J}z_t\ge 1 ,
\end{equation}
obtained by summing over ordered $h$-tuples of distinct indices (the $j$-th
choice leaves at least $h-j$ remaining mass, giving at least $h!$ in total, and
each $h$-subset is counted $h!$ times).

Fix a machine $i$ and define $z_t=\ind_{\{\pi_t=i\}}\min\{1,a p_{e_t i}\}$ for
$t>s$ (with $z_t=0$ on zero jobs), counting each large proposal as $1$ and
measuring small proposals in units of $1/a$. Applying~\eqref{eq:reverse}
iteratively to each fixed $b$-subset gives
\[
 \E\sum_{|J|=b}\;\prod_{t\in J}z_t
 \le\sum_{|J|=b}\;\prod_{t\in J}\frac{aD_{\mathrm{P}}}{t}
 \le\frac{(2a^2 D_{\mathrm{P}})^b}{b!}
 \le(\ee/8)^b\le\ee^{-b},
\]
using $\sum_{t>s}1/t\le 2a$, $b=4096a^2$, and $D_{\mathrm{P}}=256$. Each product uses
$b\le k$ offsets, so~\eqref{eq:esym} and a union bound show that with
probability at least $1-m\ee^{-b}$, every machine receives at most $b$ large
proposals and at most $K=b/a$ work in small proposals after $s$. Call this
event $\mathcal G$.

On $\mathcal G$, accepted large proposals add at most $2K$ by the quota, so
$\PrimaryLoad_i\le 3K$ after adding small proposals, and $|J_r|\le b|I_r|$. Moreover, at any
rejection the quota counter already exceeded $2K-1$, of which at most $K$ came
from small proposals. Hence
\begin{equation}\label{eq:evidence}
 \pi_t=i\ \text{ and the proposal is rejected}
 \ \Longrightarrow\
 \sum_{\substack{u<h<t:\ \pi_h=i\\\text{large and accepted}}}
             p_{e_h i}>K-1 .
\end{equation}

\subsection{Counting Distinct Rejecting Primaries}\label{sec:count}

On $\mathcal G$, a history with too many kept jobs must have many distinct
primaries, since $|J_r|\le b|I_r|$. Consider the first time the backward
scan encounters such a primary. Bounding the probability that its
list meets the marked set brings in the large factor $D_{\mathrm{list}}$
from~\eqref{eq:reverse}, but~\eqref{eq:evidence} also certifies that more than
$K-1$ units of large proposals to that primary were accepted earlier. These
proposals appear as \emph{repeats} later in the reverse scan and are governed
by the much smaller factor $D_{\mathrm{P}}$.

The obstacle is that we cannot condition on which proposals were accepted
without destroying the backward exposure. Instead, we pack the unknown
acceptance set into an unconditional sum: give each earlier proposal of size
$p$ weight $1$ if skipped and $\ee^p-1$ if included, so summing over all
subsets of the certified acceptances expands to
$\prod_p(1+(\ee^p-1))>\ee^{K-1}$ without guessing which positions were
accepted. Attaching a penalty of $\ee^{-K/2}$ to each first encounter
neutralizes the cost of meeting the marked set in expectation. For each new
primary, summing over the possible earlier acceptances pays for the factor
$\ee^{-K/2}$ and leaves more than $\ee^{K/2-1}$. We use part of this surplus
to account for the jobs that connect the selected positions in the backward scan.

Because the actual search depends on assignments that
have yet to be revealed, we score candidate subsets
using only the proposals and lists. The first occurrence of a primary in the backward scan
must explain how the search reached it, so we require
its list to meet the marked set. Once we add this list
to the marked set, the primary itself is marked.
Every subsequent occurrence therefore meets the marked
set automatically, allowing us to use the sharper
primary-demand bound in~\eqref{eq:reverse}. A repeated primary can still introduce a new machine
needed to continue the search, as at $t_2$ in
Figure~\ref{fig:trace}. We therefore add the list of
every selected job to the marked set.

For root $r$, score each
$J\subseteq\{s+1,\ldots,n'\}$
with $|J|\le k$ by scanning $J$ in decreasing order from initial weight $1$,
$I=\varnothing$, and $V=\{r\}$. Give $J$ weight zero unless every selected position
contains a positive job with a large proposal and
at most $a$ distinct primaries occur in $J$. At each allowed position $t$ (with
$e=e_t$), multiply the weight by
\begin{equation}\label{eq:weight}
 \begin{cases}
 \displaystyle \ee^{-K/2}\min\left\{1,\,
       \frac{1}{\epsilon}\sum_{i\in V\cap C_t}p_{ei}\right\},
                     & \pi_t\notin I,\\[6pt]
 \exp(p_{e,\pi_t})-1,   & \pi_t\in I ,
 \end{cases}
\end{equation}
and add $\pi_t$ to $I$ and $C_t$ to $V$. Let $\mathcal W_r$ be the sum of weights over all
such $J$ (including $1$ for $J=\varnothing$). The contact term in~\eqref{eq:weight} measures how much
work the job could contribute to the machines already
in $V$. If its receiver lies in $V$ and the assignment
is non-tiny, this term equals $1$. For a tiny assignment
whose receiver $i$ lies in $V$, it is at least
$p_{ei}/\epsilon$.
This distinction allows the same witness sum to control
both the number of non-tiny assignments and the total
work of tiny assignments.

\paragraph{Upper bound on $\E \mathcal W_r$.}
Under full independence, condition on the exposed suffix and fix a partial
subset of it, fixing $I$ and $V$ with $|I|\le a$ and $|V|\le V_{\max}=1+k(d+1)$.
Skipping $t$ gives factor $1$. For a repeat, sum the primary bound
in~\eqref{eq:reverse} over $I$ and use $\ee^p-1\le 2p$ for
$p\in[0,1]$. For a new primary, bound the minimum
in~\eqref{eq:weight} by its second argument and sum the list bound
over $V$. Thus the expected sum of the extension factors at $t$
is at most
\[
 1+\frac{2aD_{\mathrm{P}}}{t}+
 \frac{\ee^{-K/2}V_{\max}D_{\mathrm{list}}}{\epsilon t}.
\]
The last numerator after substituting $\epsilon=1/k$ is at most $1$,
since $V_{\max}D_{\mathrm{list}}k\le 2^{36}Ra^{10}$ and
$\ln(2^{36}Ra^{10})\le 100a<K/2$. Summing over partial subsets and
iterating over $t>s$ yields
\begin{equation}\label{eq:W}
 \E \mathcal W_r\le\exp\bigl(2a(2aD_{\mathrm{P}}+1)\bigr)\le\exp(1025a^2).
\end{equation}

Because every subset uses at most $k$ offsets, \eqref{eq:W} holds under
$k$-wise independence as well.

\paragraph{A history with $a$ rejecting primaries.}
Suppose $|I_r|\ge a$ on $\mathcal G$. In the reverse scan, pick the first kept
position of each new primary until $a$ primaries appear. For each picked
position whose receiver is not $r$, also include the job that marked its
receiver. That marking job occurs earlier in the reverse scan.
If it was not itself picked, its primary already appeared at a picked
position preceding it in the scan. Being a rejection, the marking job
is a large proposal. It therefore receives repeat weight
$\exp(p_{e,\pi_t})-1>1/a$ and inserts its list into $V$ without a
contact test. In particular, it needs no further marking job of its own.

Every first position now meets $V$ at its receiver with size exceeding
$\epsilon$, making the minimum in~\eqref{eq:weight} equal to $1$. For each of
the $a$ primaries, we may also append any subset of its earlier large
acceptances from~\eqref{eq:evidence}. These lie after its first position in the
reverse scan, are disjoint from the chosen fallbacks, and only enlarge $V$.
Because every selected position is a large proposal to one of the $a$ chosen
primaries, on $\mathcal G$ at most $ab=k$ positions are used in total. Summing
over all such subsets and accounting for at most $a$ marking jobs gives
\begin{equation}\label{eq:largeW}
 \mathcal W_r\ge a^{-a}\ee^{-aK/2}\ee^{a(K-1)}
      \ge\exp(2046a^2),
\end{equation}
as $1+\ln a\le 2a$.

\paragraph{More than one unit of tiny work.}
Group the tiny fallback assignments at $r$ by their primary $i$. On $\mathcal G$,
each group has at most $b$ jobs, so dividing its work at $r$ by $b\epsilon$
yields $z_i\le 1$. If total tiny work at $r$ exceeds $1$, then $\sum_i z_i>a$
since $b\epsilon=1/a$.

Pick $a$ distinct groups and one representative job from each. Because $r\in V$
from the start, the minimum in~\eqref{eq:weight} is at least $p_{er}/\epsilon$
for each representative $e$. Summing products of these bounds over all choices
of $a$ groups and representatives gives at least
\[
 b^a\sum_{|I|=a}\;\prod_{i\in I}z_i\ge 1
\]
by~\eqref{eq:esym}. Appending any subset of earlier large acceptances at each
chosen primary again uses at most $k$ positions, and all resulting subsets are
distinct (the first reverse-order occurrence of each primary identifies its
tiny representative). The acceptance factors again yield~\eqref{eq:largeW}.

Fix the permutation and offsets. The \emph{same} sum $\mathcal W_r$
contains the witnesses for every start $u\ge s$ and every choice of
fallback receivers. Let $\mathcal A_r$
be the event that some such run violates a bound in Lemma~\ref{lem:hist}
at $r$. On $\mathcal G$, the primary load is already bounded and
$|J_r|\le b|I_r|$. The preceding two arguments therefore give
\[
 \mathcal G\cap\mathcal A_r
 \subseteq \{\mathcal W_r\ge\exp(2046a^2)\}.
\]
By~\eqref{eq:W} and Markov's inequality,
$\Pr[\mathcal G\cap\mathcal A_r]\le\ee^{-1021a^2}$. This bound applies
even if the start is chosen from the observed loads. Taking a union
bound over roots and adding $\Pr[\mathcal G^c]$ proves Lemma~\ref{lem:hist}.
\hfill$\square$

\subsection{Truncated Weights and Long Lists}\label{sec:greedy}

From now on fix any start $u$, root $r$, and outcome satisfying
Lemma~\ref{lem:hist}. We can use the actual greedy decisions. There are at
most $k$ kept jobs and the marked set $\mathcal M_r$ has size
$m_r=|\mathcal M_r|\le 1+k(d+1)$.

Write $\omega_j(h)$ for the fallback weight on $j$ after position $h$.
For each $j\in\mathcal M_r$, freeze its load and weight at its deadline,
writing $\bar L_j(h)$ and $\bar\omega_j(h)$ for the resulting values.
Both include tiny assignments through the deadline. If a kept job $e_t$
goes to $i$, the deadline of $i$ is at least $t$ and that of every
$j\in C_t$ is at least $t-1$. Thus the weights used by greedy at $t$
are still available in the truncated history. Monotonicity gives
\begin{equation}\label{eq:compare}
 \zeta_t:=p_{e_t i}\omega_i(t-1)
 \le p_{e_t j}\bar\omega_j(h)
 \qquad (j\in C_t,\ h\ge t-1).
\end{equation}
The deadline freezes the weight used in the comparison, while prices keep
evolving on the full prefix, so we can still use~\eqref{eq:compare}
when a later price change calls for this comparison.

\paragraph{Long lists.}
Suppose $|C_t|\ge d$. If $d$ machines in $C_t$ each had load greater than
$K+1$ just before $t$, each would have more than $K$ units of non-tiny
work. All these earlier assignments belong to $J_r$ because the deadlines
include $t-1$. Their receivers are distinct across the $d$ machines, so
there would be more than $dK>k$ kept jobs. Hence some $j\in C_t$ has
$\bar L_j(t-1)\le K+1$. Using $p_{e_tj}\le1$ and
$\bar\omega_j(t-1)\le\exp(\lambda\bar L_j(t-1))$ in~\eqref{eq:compare} gives
\begin{equation}\label{eq:long}
 \zeta_t\le\exp(\lambda(K+1))\qquad (|C_t|\ge d).
\end{equation}

\subsection{Short Lists via the Smoothed Maximum}\label{sec:loss}

On a short list there need not be a lightly loaded machine, so we return to
the argument of Section~\ref{sec:halving}. There we followed a maximizer
until the maximum had fallen by half; here, however, the gradient of $\Psi$
assigns positive weight even to machines outside the arrival list, and a drop
on an unlisted machine would be useless since greedy never compared with it.

Fix $e=e_t$ and write $q_j(h),x_{ej}(h)$ for the prices and fractions on
$F_h$. Set $c_j(h)=q_j(h)^{-1/a}$, $c_j(n'+1)=0$, and
$v_j(h)=p_{ej}^{-1/a}c_j(h)$. Freeze every unlisted coordinate at its arrival
value and let the listed coordinates follow the prices. By
Lemma~\ref{lem:interface}(ii), unlisted coordinates start below half the
maximum, so their joint norm remains strictly below the initial maximum even if
held fixed forever; sending the listed coordinates to zero therefore forces a
constant fractional drop. Moreover, because prices only rise, freezing the
unlisted coordinates can only shrink the partial derivatives on listed
machines, ensuring that the entire drop is charged exclusively to options
available to greedy at arrival.

\begin{lemma}[Comparison on the original list]\label{lem:loss}
For a kept job $e=e_t$ with $|C_t|<d$, let
$v_{\max}=\max_{j\in S_e}(p_{ej}q_j(t))^{-1/a}$. Then
\begin{equation}\label{eq:loss}
 \frac{v_{\max}}{8}\ \le\
 \sum_{h=t}^{n'}\sum_{j\in C_t}
 x_{ej}(h)\,p_{ej}^{-1/a}\bigl(c_j(h)-c_j(h+1)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
For $t\le h\le n'+1$, define the hybrid vector
\[
 z_j(h)=
 \begin{cases}
 v_j(h) & j\in C_t,\\
 v_j(t) & j\in S_e\setminus C_t.
 \end{cases}
\]
With $\Psi$ and $\kappa\le\sqrt 2$ from Section~\ref{sec:smooth}, we have
$\Psi(z(t))\ge v_{\max}$, while at $h=n'+1$ all listed coordinates are $0$ and every
unlisted coordinate is at most $v_{\max}/2$, giving $\Psi(z(n'+1))\le \kappa v_{\max}/2$.

Because prices never decrease, $v(h)\le z(h)$ coordinatewise. For every
$j\in C_t$ and $h\le n'$, $\partial_j\Psi(z(h))$ has the same numerator as
$\partial_j\Psi(v(h))$ and a no smaller denominator, so
\[
 \partial_j \Psi(z(h))=\frac{v_j(h)^\gamma}{\Psi(z(h))^\gamma}
 \le\partial_j \Psi(v(h))\le \kappa x_{ej}(h)
\]
by~\eqref{eq:soft}. Applying~\eqref{eq:gradient} to consecutive pairs
$z(h),z(h+1)$ and telescoping gives
\[
 (1-\kappa/2)v_{\max}\le \kappa\sum_{h=t}^{n'}\sum_{j\in C_t}
 x_{ej}(h)p_{ej}^{-1/a}\bigl(c_j(h)-c_j(h+1)\bigr).
\]
Dividing by $\kappa$ yields~\eqref{eq:loss}, since $1/\kappa-1/2>1/8$.
\end{proof}

\subsection{Summing Charges Prefix by Prefix}\label{sec:potential}

It remains to sum~\eqref{eq:loss} over jobs. In the unit case we counted
the jobs choosing $j$ on $F_h$. Here the quantity we control is
$\sum_{e\in F_h}p_{ej}x_{ej}(h)\le D$, whereas the coefficient of the drop in
\eqref{eq:loss} is $p_{ej}^{-1/a}x_{ej}(h)$. The greedy
comparison~\eqref{eq:compare} contributes a factor $p_{ej}$ on the right, so
we choose the power $\beta$ of this inequality to match:
\[
 p_{ej}^{\beta}p_{ej}^{-1/a}=p_{ej}
 \qquad\text{which gives}\qquad \beta=1+1/a.
\]
In the unit case we multiplied the price factor by the greedy weight;
here the comparison raises that weight to the power $\beta$, so we track
\[
 T_j(h)=c_j(h)\bar\omega_j(h)^\beta,
 \qquad j\in\mathcal M_r .
\]

Initialize every $T_j$ at $1$ before stabilizing prices on $F_u$. Between
positions $h$ and $h+1$, first update $c_j$ at fixed weight
$\bar\omega_j(h)$. A fallback assignment at $h+1$ then updates its
receiver's weight if the receiver is marked and its deadline is at
least $h+1$. After $n'$, set all $c_j$ to $0$. Let $T_i^-(t)$ be the value just
before the assignment at $t$, and $\Delta^+$ the sum of all upward jumps. Since
every potential starts at $1$ and ends at $0$, the total downward drop is
$m_r+\Delta^+$, and the sum of peak values across $\mathcal M_r$ is also at most
$m_r+\Delta^+$. We include the terminal drop in the former sum, so that
a job can use the final prefix for comparison even
when none of its listed prices ever rises.

\begin{lemma}[Short-list contribution]\label{lem:pay}
Writing $i_t$ for the actual receiver of $e_t$,
\[
 \sum_{\substack{t\in J_r\\ |C_t|<d}}
 p_{e_t i_t} T_{i_t}^-(t)\le 8D(m_r+\Delta^+).
\]
\end{lemma}
\begin{proof}
Multiply~\eqref{eq:loss} by $\zeta_t^\beta$. At the receiver $i=i_t$, the
definition of $v_{\max}$ yields
\[
 \zeta_t^\beta v_{\max}\ge \zeta_t^\beta p_{ei}^{-1/a}c_i(t)
             =p_{ei}T_i^-(t).
\]
For every $j\in C_t$ and $h\ge t$, \eqref{eq:compare} gives
\[
 \zeta_t^\beta p_{ej}^{-1/a}
 \le \bigl(p_{ej}\bar\omega_j(h)\bigr)^\beta p_{ej}^{-1/a}
 = p_{ej}\bar\omega_j(h)^\beta.
\]
Combining these bounds,
\[
 p_{ei}T_i^-(t)\le 8\sum_{h=t}^{n'}\sum_{j\in C_t}
 p_{ej}x_{ej}(h)
 \underbrace{\bar\omega_j(h)^\beta
             \bigl(c_j(h)-c_j(h+1)\bigr)}_{\text{potential drop at }j
             \text{ after position }h}.
\]
Fix a drop at machine $j$ after position $h$. Every job charging it belongs to
$F_h$ and is evaluated at the prices of $F_h$. By Lemma~\ref{lem:interface}(i),
\[
 \sum_{\substack{t\in J_r:\ t\le h\\ j\in C_t,\ |C_t|<d}}
 p_{e_tj}x_{e_tj}(h)
 \le \sum_{e\in F_h} p_{ej}x_{ej}(h) \le D.
\]
A potential drop of size $\delta$ thus absorbs total charge at most $8D\delta$.
Summing over all drops yields $8D(m_r+\Delta^+)$.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:late}]
A fallback assignment of size $p$ through its receiver's deadline
increases $T_i$ by
\[
 \bigl((1+\lambda p)^\beta-1\bigr)T_i^-
 \le \bigl(\ee^{\beta\lambda p}-1\bigr)T_i^-
 \le 3\lambda pT_i^-,
\]
where $p\le1$ and $\beta\le3/2$. We bound $\sum pT_i^-$ in three parts.
\begin{itemize}
\item \emph{Tiny assignments} contribute at most $m_r+\Delta^+$.
Indeed, each machine receives at most one unit of tiny work, and we
can bound each $T_i^-$ by that machine's peak value.
\item \emph{Short-list kept jobs} contribute at most $8D(m_r+\Delta^+)$ by
Lemma~\ref{lem:pay}.
\item \emph{Long-list kept jobs} satisfy $p>1/k$, $c_i(t)\le 1$,
and~\eqref{eq:long}, so each contributes at most
\[
 pT_i^-\le p\omega_i(t-1)^\beta=p^{1-\beta}\zeta_t^\beta\le k^{1/a}\exp(\beta\lambda(K+1)),
\]
with at most $k$ such jobs.
\end{itemize}
Setting $M_{\mathrm{long}}=k^\beta\exp(\beta\lambda(K+1))$, we have
$M_{\mathrm{long}}/k\ge\exp(\beta\lambda K)=\ee^{a+1}$, so $m_r\le k(a^2+3)\le M_{\mathrm{long}}$ for
$a\ge 2$. Therefore
\[
 \Delta^+\le 3\lambda\bigl[M_{\mathrm{long}}+(8D+1)(m_r+\Delta^+)\bigr],
\]
giving $\Delta^+\le (3078/1021)M_{\mathrm{long}}<4M_{\mathrm{long}}$ for $\lambda=1/4096$. At the root,
the deadline is $n'$, $c_r(n')\ge(2m)^{-1/a}\ge 1/R$, and
$T_r(n')=c_r(n')\omega_r(n')^\beta\le 1+\Delta^+\le 5M_{\mathrm{long}}$.
Taking logarithms yields
\begin{equation}\label{eq:last}
 \ln \omega_r(n')\le
 \lambda(K+1)+\ln k+\frac{a\ln 2+\ln 5}{\beta}\le 7.6a,
\end{equation}
since $\ln k=\ln(4096a^3)\le 5.3a$ for $a\ge 2$ and $a\beta\ge 3$.
The lower bound on weights in Section~\ref{sec:greedy-rule} now gives
\[
 \FallbackLoad_r(n')\le\frac{\ln\omega_r(n')}{\ln(1+\lambda)}
 \le\frac{7.6a}{\lambda-\lambda^2/2}<8K .
\]
Lemma~\ref{lem:hist} gives $\PrimaryLoad_r\le 3K$ on the same event.
\end{proof}

\section{Constructing Prices and Backup Lists}\label{sec:prices}

We now construct the lists and prices promised by Lemma~\ref{lem:interface}.
For each job we already have intervals of lengths $x_{ei}$ that select the
primary; lengthening them makes more machines available for comparison.
The preceding proof tells us how far to go: it suffices either to offer $d$
distinct machines or to include every option within a factor $R$ of the
minimum cost. We first obtain these alternatives at given prices, then use the
lengths of the new intervals to decide which prices to raise.

\subsection{From a Fractional Assignment to Distinct Alternatives}\label{sec:lists}

Fix a positive job $e$ and suppress its index on the interval lengths.
The numerator in~\eqref{eq:soft} is proportional to $q_i^{-\nu}$. Doubling
the price as in Section~\ref{sec:warm} would divide this score by $2^\nu$,
so we instead double $q_i^\nu$ to halve the score at each step. After
$\ell_i$ updates we have $q_i=2^{\ell_i/\nu}$. Write $w_i=p_{ei}q_i$,
$w_{\min}=\min_{i\in S_e}w_i$, and $p_{\min}=\min_{i\in S_e}p_{ei}$.
Normalizing~\eqref{eq:soft} so that every score lies in $(0,1]$ gives
\begin{equation}\label{eq:primary}
 r_i=\left(\frac{p_{\min}}{w_i}\right)^\nu
     =2^{-\ell_i}\left(\frac{p_{\min}}{p_{ei}}\right)^\nu,\qquad
 S_x=\sum_i r_i,\qquad x_i=\frac{r_i}{S_x}.
\end{equation}
Placing half-open intervals of lengths $x_i$ consecutively in machine order on
$[0,1)$, the interval containing $U_t$ selects the primary $\pi_t$.

To build the backup list, we scale up $x_i$ and cap each interval at length
$1$. Whenever the capped layout has total length at least $d$, the $d$ equally
spaced query points $U_t,U_t+1,\ldots,U_t+d-1$ hit $d$ distinct intervals.
Simply multiplying $x_i$ by $d$ can fall short after capping if one machine
dominates $x_i$ (Figure~\ref{fig:tail}). Instead, sort the fractions as
$x_{(1)}\ge x_{(2)}\ge\cdots$ (padding with zeros) and let
$\tau=1-\sum_{h=1}^{d-1}x_{(h)}$ be the tail mass outside the $d-1$ largest
entries. When $\tau>0$, scaling by $d/\tau$ gives the tail length $d$
before capping and guarantees total length at least $d$ after capping.

Conversely, we never need to scale past $R^\nu/\max_i x_i$, since at that scale
every option with $w_i\le Rw_{\min}$ already reaches length $1$ (as
$x_i/\max_j x_j=(w_{\min}/w_i)^\nu$). We therefore use the smaller of the two scales,
\begin{equation}\label{eq:backup}
 \tau=1-\sum_{h=1}^{d-1}x_{(h)},\qquad
 \alpha=\min\left\{\frac d\tau,\frac{R^\nu}{\max_i x_i}\right\},
 \qquad y_i=\min\{1,\alpha x_i\},
\end{equation}
with $d/0=+\infty$. Laying out half-open intervals of lengths $y_i$ in machine
order starting at $0$, we let $C_t$ consist of $\pi_t$ together with the owners
of all query points $U_t+\ell$ ($0\le\ell\le d-1$) that fall inside this
layout.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.72cm,y=.60cm,font=\small]
\foreach \x in {0,...,5}{
 \draw[black!22,thin] (\x,-.08)--(\x,2.65);
 \node[below,font=\footnotesize] at (\x,-.03) {\x};
}
\foreach \y/\name in {2/Primary,1/Multiply by five,0/Scale by the tail}{
 \node[anchor=east] at (-.1,\y+.32) {\name};
}
\foreach \y/\start/\step in {2/.8/.05,1/1/.25,0/1/1}{
 \fill[navy] (0,\y) rectangle (\start,\y+.64);
 \foreach \idx/\tone in {0/teal,1/teal!58,2/teal!33,3/teal!18}{
 \draw[draw=white,line width=.35pt,fill=\tone] (\start+\idx*\step,\y) rectangle ++(\step,.64);}
}
\foreach \idx in {0,...,4}{
 \fill[black] (\idx+.38,.32) circle (1.65pt);
 \draw[white,line width=.45pt] (\idx+.38,.32) circle (1.95pt);}
\end{tikzpicture}
\caption{Five machines with priced costs proportional to $(1,2,2,2,2)$ for
$m=8$, $\nu=4$, $d=5$, $R=4$. The primary fractions are
$(.8,.05,.05,.05,.05)$. Scaling by $5$ yields total length $2$ after capping,
whereas scaling by $d/\tau=100$ makes all five machines available. Dots mark
the five query points at offset $.38$.}\label{fig:tail}
\end{figure}

\begin{lemma}[Coverage of a short list]\label{lem:list}
For every offset, $|C_t|\le d+1$, $\sum_i y_i\le 2d-1$, and
\[
 |C_t|<d\quad\Longrightarrow\quad
 \{i\in S_e:p_{ei}q_i\le Rw_{\min}\}\subseteq C_t .
\]
\end{lemma}
\begin{proof}
The $d$ query points plus $\pi_t$ give $|C_t|\le d+1$. The $d-1$ largest
fractions contribute at most $d-1$ to $\sum_i y_i$, and the tail contributes at
most $\alpha\tau\le d$. If the layout has length at least $d$, all $d$ query
points fall inside it and hit distinct intervals (each has length at most $1$).

When $\alpha=d/\tau$ with $\tau>0$, either no tail interval is capped (so the
tail alone has length $d$) or some tail interval is capped (so it and the $d-1$
largest intervals are all capped, again giving length at least $d$). Hence
$|C_t|<d$ forces $\alpha=R^\nu/\max_i x_i$ and total length strictly below $d$.
Every option with $w_i\le Rw_{\min}$ then has an interval of length $1$ inside
$[0,d)$, which must contain one of the points $U_t+\ell$ ($0\le\ell\le d-1$).
\end{proof}

\subsection{Stabilizing Prices}\label{sec:stabilize}

For a fixed job, the primary interval on $i$ has length $x_i$ and the
backup interval has length $y_i$. Under a continuous uniform offset, the
first is the probability of proposing $i$, while the second bounds the probability
that a backup query hits $i$ (since the query points are one unit apart).
Thus the two demands on machine $i$ from job $e$ are $p_{ei}x_{ei}$ and
$p_{ei}y_{ei}$. We will account for the finite grid of offsets in
Section~\ref{sec:incidence}.

As in~\eqref{eq:warmupdate}, we discount backup demand, this time allowing
an extra factor $d$ because the total length of the backup intervals
can be of order $d$, together with the factor $R$ for costs up to $Rw_{\min}$.
The product $Rd$ will be the scale of the backup area in the proof of Lemma~\ref{lem:price}.

For later use write the two interval lengths with a common numerator $r_i$.
If $S_{\mathrm{tail}}=S_x\tau$ is the sum of scores outside the $d-1$
largest, then $x_i=r_i/S_x$ and
\[
 S_y=S_x/\alpha=\max\{S_{\mathrm{tail}}/d,\max_i r_i/R^\nu\},
 \qquad y_i=\min\{1,r_i/S_y\}.
\]

\paragraph{The price test.}
Changing one score can affect every fraction in a row. To avoid recomputing
them all, write $\roundd{z}$ for the largest power of two at most $z>0$, and
define the rounded estimates
\[
 \widehat x_i=\frac{r_i}{\roundd{S_x}},\qquad
 \widehat y_i=\min\left\{1,\frac{r_i}{\roundd{S_y}}\right\}.
\]
We use $\widehat x_i,\widehat y_i$ only in the price test.
As long as the rounded denominators stay fixed, only the entry whose
score changed needs updating. Moreover,
\[
 x_i\le\widehat x_i\le 2x_i,\qquad
 y_i\le\widehat y_i\le\min\{1,2y_i\},
\]
so rounding can trigger a price increase sooner but never hides excess demand.
Start with $q_i=1$ ($\ell_i=0$), stabilize the positive rows of the early
prefix, and insert each subsequent positive row at the current prices. To
stabilize, repeatedly increment $\ell_i$ by one for the smallest $i$ satisfying
\begin{equation}\label{eq:update}
 \sum_{e\in F_t}p_{ei}
       \left(\widehat x_{ei}+\frac{\widehat y_{ei}}{Rd}\right)>D,
 \qquad D=128,
\end{equation}
where the sum runs over positive jobs, stopping when no machine satisfies the
test. At these \emph{stable} prices, the interval queries of
Section~\ref{sec:lists} use the exact lengths $x_i,y_i$ (as $\widehat x_i$ need
not sum to $1$).

\begin{lemma}[Bounded, order-independent prices]\label{lem:price}
On a valid prefix, the update rule terminates with $\sum_i q_i\le 2m$
throughout, and the final prices depend only on the prefix multiset. At
stability, every machine $i$ satisfies
\begin{equation}\label{eq:stable}
 \sum_{e\in F_t}p_{ei}x_{ei}\le D,\qquad
 \sum_{e\in F_t}p_{ei}y_{ei}\le RdD .
\end{equation}
\end{lemma}

\paragraph{The area potential.}
In the unit-job proof (Lemma~\ref{lem:warmprice}), we bounded price increases
by charging each job separately for each of its at most three eligible
machines. When a job can have up to $m$ choices, we instead measure the
combined effect of all price increases on a job through a single area
potential.

Both interval layouts arise from the same sweep. Raise a cost threshold
$w$ from $0$ upward, letting machine $j$ supply mass $(w/w_j)^\nu$
until it hits $1$. For a positive job $e$, the total mass at threshold $w$ is
\[
 G_e(w)=\sum_{j\in S_e}\min\{1,(w/w_j)^\nu\}.
\]
At $w_x=p_{\min}S_x^{-1/\nu}$ the individual contributions are exactly
the primary lengths $x_j$, while continuing to $w_y=p_{\min}S_y^{-1/\nu}$
gives the backup lengths $y_j$. From~\eqref{eq:primary}, \eqref{eq:backup}, and
Lemma~\ref{lem:list},
\[
 G_e(w_x)=1,\quad w_x\le w_{\min},
 \qquad G_e(w_y)\le 2d-1,\quad w_y\le Rw_{\min}.
\]

At any positive threshold where machine $i$ supplies less than one unit,
raising $q_i$ reduces its contribution to the curve. To measure this loss, look at the area between
the curve and a horizontal target, counting only the part below the target.
For the primary intervals the natural target is $1$. For backups we use
$2d$, so the curve stays below the target all the way to $w_y$, even when
some intervals have reached their cap. Integrating up to $Rw_{\min}$ also
bounds the area for a job with too few machines ever to supply $2d$ units.
Figure~\ref{fig:shortfall} shows one price increase.

Writing $w_{e,\min}=\min_{j\in S_e}p_{ej}q_j$ and $(z)_+=\max\{z,0\}$,
sum these two areas over positive jobs in the prefix to obtain
\[
 \mathcal F=\sum_e\int_0^{Rw_{e,\min}}
 \left[(1-G_e(w))_++\frac{(2d-G_e(w))_+}{Rd}\right]\,dw .
\]
The first shortfall vanishes by $w_{e,\min}$, where a cheapest machine
alone supplies one unit, so its area is at most $w_{e,\min}$. The backup
area lies in a rectangle of height $2d$ and width $Rw_{e,\min}$, so the
discount in~\eqref{eq:update} bounds its contribution by $2w_{e,\min}$.
Since $\sigma^*$ has scaled load at most $1$ per machine,
\begin{equation}\label{eq:area-upper}
 \mathcal F\le 3\sum_e w_{e,\min}
 \le 3\sum_e p_{e,\sigma^*(e)}q_{\sigma^*(e)}\le 3\sum_i q_i .
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,>=Stealth]
\colorlet{increase}{orange!85!black}
\colorlet{addedarea}{orange!43}
\colorlet{oldarea}{navy!14}
\begin{scope}[x=4.38cm,y=1.73cm]
  \node at (.65,1.92) {\small Primary demand};
  \fill[oldarea] (0,1) -- (0,0)
   -- plot[domain=0:.945742,samples=42] (\x,{1.25*\x^4}) -- cycle;
  \fill[addedarea] (0,0)
   -- plot[domain=0:.945742,samples=42] (\x,{1.25*\x^4})
   -- (1.074570,1) -- plot[domain=1.074570:0,samples=42] (\x,{.75*\x^4}) -- cycle;
  \draw[black!55,thin] (0,1)--(1.32,1);
  \draw[navy,thick] plot[domain=0:1,samples=40] (\x,{1.25*\x^4})
    plot[domain=1:1.25,samples=22] (\x,{1+.25*\x^4});
  \draw[increase,thick,dashed] plot[domain=0:1.189207,samples=46] (\x,{.75*\x^4})
    plot[domain=1.189207:1.25,samples=8] (\x,{1+.25*\x^4});
  \draw[->] (0,0)--(1.35,0) node[right] {$w$};
  \draw[->] (0,0)--(0,1.72) node[left] {$G_e(w)$};
  \node[left] at (0,1) {$1$};
  \node[below] at (0,0) {$0$};
  \draw (1,0)--(1,-.045) node[below] {$1$};
\end{scope}
\begin{scope}[xshift=7.30cm,x=1.12cm,y=.243cm]
  \node at (2.56,13.67) {\small Backup demand};
  \fill[oldarea] (0,10)--(0,0)
    -- plot[domain=0:1,samples=28] (\x,{1.25*\x^4})
    -- plot[domain=1:2,samples=32] (\x,{1+.25*\x^4}) -- (4,5) -- (4,10) --cycle;
  \fill[addedarea] (0,0)
    -- plot[domain=0:1,samples=28] (\x,{1.25*\x^4})
    -- plot[domain=1:1.189207,samples=14] (\x,{1+.25*\x^4})
    -- plot[domain=1.189207:0,samples=28] (\x,{.75*\x^4}) -- cycle;
  \fill[addedarea] (4,5) rectangle (4.756828,10);
  \draw[black!55,thin] (0,10)--(4.756828,10);
  \draw[black!60,densely dotted] (4,0)--(4,10) (4.756828,0)--(4.756828,10);
  \draw[navy,thick] plot[domain=0:1,samples=28] (\x,{1.25*\x^4})
    plot[domain=1:2,samples=32] (\x,{1+.25*\x^4}) -- (4.756828,5);
  \draw[increase,thick,dashed] plot[domain=0:1.189207,samples=36] (\x,{.75*\x^4})
    plot[domain=1.189207:2,samples=26] (\x,{1+.25*\x^4}) -- (4.756828,5);
  \draw[->] (0,0)--(5.28,0) node[right] {$w$};
  \draw[->] (0,0)--(0,12.22) node[left] {$G_e(w)$};
  \node[left] at (0,10) {$2d$};
  \node[left] at (0,5) {$5$};
  \node[below] at (0,0) {$0$};
  \draw (2,0)--(2,-.32) node[below] {$2$};
  \draw (4,0)--(4,-.32) node[below] {$4$};
  \draw (4.756828,0)--(4.756828,-.32) node[below] {$4.76$};
\end{scope}
\begin{scope}[yshift=-.91cm]
  \draw[navy,thick] (.8,0)--(1.42,0) node[right,black] {before};
  \draw[increase,thick,dashed] (3.38,0)--(4.00,0) node[right,black] {after};
  \fill[oldarea] (5.82,-.11) rectangle (6.35,.11);
  \node[right] at (6.40,0) {original area};
  \fill[addedarea] (9.18,-.11) rectangle (9.71,.11);
  \node[right] at (9.76,0) {added area};
\end{scope}
\end{tikzpicture}
\caption{One update for the row in Figure~\ref{fig:tail}, with initial costs
$(1,2,2,2,2)$. Raising the first cost to $2^{1/4}$ lowers $G_e$ near the
origin. The primary shortfall grows there. The backup shortfall also gains
area as its upper integration limit moves from $4$ to $4\cdot2^{1/4}$.
The right panel shows the area before discounting by $1/(Rd)$.}
\label{fig:shortfall}
\end{figure}

The area potential gives a direct way to bound the
total increase in prices. Appendix~\ref{app:priceproof}
shows that, as long as the current prices sum to at most
$2m$, whenever machine $i$ triggers~\eqref{eq:update},
raising $q_i$ by $\Delta=q_i(2^{1/\nu}-1)$ increases
$\mathcal F$ by more than $8\Delta$. Since all prices start at one and inserting a job can
only add area, summing these increases gives
$
    8\sum_i(q_i-1)
    \le \mathcal F
    \le 3\sum_i q_i$,
where the second inequality is~\eqref{eq:area-upper}.
It follows that
$
    \sum_i q_i\le \frac85m<2m$,
closing the induction and bounding the number of price
updates. Appendix~\ref{app:priceproof} also shows that every
insertion order reaches the same least stable price
vector.

\subsection{Completing the Proof of Lemma~\ref{lem:interface}}\label{sec:incidence}

For each positive $e\in F_t$, let $\pi(e)$ and $C(e)$ be the outputs if $e$
arrives last and $U$ is uniform on $\mathcal U_Q$ ($Q>n'$). Any interval of
length $z\le 1$ holds at most $Qz+1$ points of $(1/Q)\mathbb Z$, so the
probability that $U$ (or one of its integer translates) lands in it is at most
$z+1/Q$. Applying~\eqref{eq:stable} yields
\[
 \sum_{e\in F_t}p_{ei}\Pr[\pi(e)=i]\le D+n'/Q,\qquad
 \sum_{e\in F_t}p_{ei}\Pr[i\in C(e)]\le D+RdD+2n'/Q,
\]
which implies~\eqref{eq:inc} since $n'/Q<1$. Together with Lemmas~\ref{lem:list}
and~\ref{lem:price}, this proves Lemma~\ref{lem:interface}.
(Appendix~\ref{app:exact-primary} also notes how to replace the primary with a
rounded exact prefix optimum while retaining the same price rule.)

\section{From a Valid Phase to the Full Algorithm}\label{sec:seed}

The phase analysis assumed a valid budget, a known horizon, and random
offsets. We first keep the budget fixed and decide when to stop early
greedy, using the same early jobs to supply the order information for
rounding. We then show how to raise the budget when a phase fails.

\subsection{A Load-Based Switching Rule}\label{sec:adaptive}

The cutoff $\lfloor n'/R\rfloor$ in
\hyperlink{alg:phase}{Algorithm~1} serves two purposes.
It keeps the early loads small and bounds the harmonic sum
for late proposals. The latter bound only improves if we
switch later. We can therefore afford to run early greedy
for as long as its maximum load remains small.

This observation gives a simple stopping rule that does
not require knowing $n'$. Switch just after the first
position $u$ at which some $\EarlyLoad_i>32a$, counting
zero jobs as positions. If this never happens, early greedy
finishes the phase. To control the harmonic sum, it suffices
to show that we are unlikely to switch too early, which
follows directly from~\eqref{eq:early} in a valid phase.

We also want to use the order of the early jobs for rounding.
In a valid phase, fix a sample length $s$. Permuting the first $s$
records preserves every prefix multiset $F_t$ for $t\ge s$ and hence
all subsequent prices (Lemma~\ref{lem:price}). For any fixed start
$u\ge s$ and fixed offsets, it also preserves the late run, which starts
with fresh counters and weights. Conditional on the unordered sample
and the ordered suffix, all distinguishable sample orders are
equiprobable.

Because the actual crossing time $u$ can depend on the sample order,
conditioning on $u$ could bias the very order we want to use. We therefore
round $u$ down to the largest power $s$ of $R$ with $s\le u$ and use
only the first $s$ records in order, while passing $F_u$ to the late rule
as a multiset. Whenever $u>n'/R$, we have
\begin{equation}\label{eq:candidates}
 u>n'/R,\quad s\le u<Rs
 \qquad\Longrightarrow\qquad n'/R^2<s\le n'.
\end{equation}
The algorithm uses $u$ as the actual end of early
greedy and $s$ only as the number of records whose
relative order is used for rounding. This interval contains at most two powers of $R$, both determined by
$n'$ alone. For each candidate we need a guarantee for \emph{all}
starts $u\ge s$ at once.

Appendix~\ref{app:seed} uses greedy alone for short samples; for longer
samples, the number of distinguishable orders determines whether to generate
offsets or---when a single job type dominates the sample---schedule copies of
that type separately from the remaining exceptions.

\begin{lemma}[Deterministic late scheduling]\label{lem:detlate}
Fix $B>0$ and $1\le s\le u$. Suppose each job in $F_u$ has a retained
option. Given the first $s$ records in order and the multiset $F_u$,
the rule of Appendix~\ref{app:seed} processes subsequent jobs online
without knowing $n'$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every decision is deterministic and uses only observed records.
The rule signals a restart if the current job has no retained option
or if the next price increase would raise a price above $2m$, including
during initialization on $F_u$. It stops before that increase or
assignment. Otherwise it assigns each positive job to a retained
machine and each zero job to its first zero-time machine.
\item In a valid phase neither signal occurs, and $\sum_i q_i\le2m$
whenever the rule maintains prices.
\item In a valid phase fix an integer $s$ with $n'/R^2<s\le n'$.
For each $u\in\{s,\ldots,n'\}$ run the rule after $u$ with fresh
late loads and weights, using the same ordered sample of length $s$
and no external load cutoff. With probability at least $1-3\delta_m$
over the arrival order, every such run incurs scaled late load at
most $11K$ on every machine.
\end{enumerate}
\end{lemma}

\begin{proposition}[Valid phase]\label{prop:phase}
In a valid phase, run early greedy until the crossing described above
and then use the late rule through the end of the suffix. With
probability at least $1-\eta$, where $\eta=(2m)^{-6}$, the scaled
makespan of this phase is at most $16K$.
\end{proposition}
\begin{proof}
Every early load is at most $32a+1$ since one job adds at most
one scaled unit. This suffices if there is no switch. A switch by
$n'/R$ would force a load above $32a$ if early greedy continued
through $\lfloor n'/R\rfloor$, an event of probability at most
$\ee m\,2^{-32a^2}$ by~\eqref{eq:early}.

For each of the at most two candidate lengths in~\eqref{eq:candidates},
apply Lemma~\ref{lem:detlate}(iii) before observing the crossing time.
Except on an event of probability at most $6\delta_m$, both candidates
give late load at most $11K$ at every allowed start. This covers the
actual start whenever the switch occurs after $n'/R$. Hence
$32a+1+11K\le16K$ bounds the scaled makespan except with probability
at most $\ee m\,2^{-32a^2}+6\delta_m\le(2m)^{-6}$, using
$2m\le2^{a^2}$ and $b=4096a^2$.
\end{proof}

\subsection{Guessing the Optimum and the Full Algorithm}\label{sec:restart}

We now remove the final assumption---a known valid budget---by wrapping the
phase algorithm in a doubling scheme, completing the proof of
Theorem~\ref{thm:main}. A job with no retained option or a price about to
exceed $2m$ certifies that our budget is too small, while a large load can
also trigger a restart even at a valid budget; Proposition~\ref{prop:phase}
bounds the chance of this third event. We keep all assignments at a restart
and return to step~2 on the remaining suffix with fresh state.

For each job write $P_e^{\min}=\min_{i\in S_e^{\mathrm{orig}}}P_{ei}$.
A fastest machine is chosen from the original options, with ties
broken by index. All counters below are local to the current phase.

\begin{center}
\begin{minipage}{\linewidth}
\hrule\smallskip
\noindent\hypertarget{alg:online}{\textbf{Algorithm 2}}\quad The online algorithm given only $m$
\smallskip\hrule\smallskip
\begin{enumerate}[label=\arabic*.,leftmargin=1.7em]
\item Assign each job to a fastest machine through the first job
with $P_e^{\min}>0$. Set $B\gets P_e^{\min}$ for that job.
\item Start a phase on the remaining suffix with zero loads and
unit weights. Store each record as it arrives and retain only
the options with $P_{ei}\le B$. Zero jobs keep their positions and go to
their first zero-time machine.
\item Run $\Gr(R-1,\EarlyLoad,S_e)$ on positive jobs until some
$\EarlyLoad_i>32a$. At this first crossing position $u$, take
the largest power $s$ of $R$ with $s\le u$.
\item Initialize the rule of Appendix~\ref{app:seed}
(Lemma~\ref{lem:detlate}) with the first $s$ records in order and
the multiset $F_u$. Use it for the subsequent jobs.
\end{enumerate}
\smallskip\hrule
\end{minipage}
\end{center}

\noindent Apply these restart tests throughout steps 2--4.
\begin{itemize}
\item Before processing a job, check whether $S_e$ is empty.
If so, or if the late rule signals a price overflow while inserting
this job, assign it to a fastest machine, set
$B\gets\max\{2B,P_e^{\min}\}$, and restart after it.
\item If the late rule signals a price overflow while initializing
on $F_u$, double $B$ and restart after $u$. The crossing job has
already been assigned.
\item After every ordinary assignment, check the total scaled load
from all rules in this phase on the receiving machine. If it exceeds
$16K$, double $B$ and restart after this job.
\end{itemize}

\begin{proof}[Proof of the competitive bounds in Theorem~\ref{thm:main}]
The empty-set test ensures that $F_u$ satisfies the hypothesis of
Lemma~\ref{lem:detlate}. By part~(i) and the tests in
\hyperlink{alg:online}{Algorithm~2}, all decisions are deterministic
functions of observed records, so each phase boundary is a stopping time.

Given the labeled history at a phase start, the remaining jobs are
uniformly permuted. In a valid phase every job retains an option,
and Lemma~\ref{lem:detlate}(ii) rules out price overflow. Until the first load
overflow the phase agrees with the run of Proposition~\ref{prop:phase}.
Loads never decrease, so the conditional restart probability is at most $\eta$.

If $\OPT=0$, step~1 schedules every job at zero cost. Otherwise let
$B_{\max}$ be the largest budget reached. Since $P_e^{\min}\le\OPT$
for every job, the first budget reaching $\OPT$, if any, is at most
$2\OPT$. All phases from then on are valid. Let $J$ count subsequent
doublings, with $J=0$ if no budget reaches $\OPT$. Iterating the
conditional bound gives $\Pr[J\ge j]\le\eta^j$ for $j\ge1$.
Since $B_{\max}\le2\OPT\cdot2^J$,
\[
 \Pr[B_{\max}>2\OPT]\le\eta,\qquad
 \E B_{\max}\le 2\OPT\sum_{j\ge0}(2\eta)^j
 =\frac{2\OPT}{1-2\eta}.
\]

Even at an invalid budget $B$, ordinary assignments use retained
options by the early rule and Lemma~\ref{lem:detlate}(i). They add
at most $(16K+1)B$ per machine, allowing one last unit beyond the
scaled cutoff. Charge any fastest-machine assignment that sets a
budget, including the first positive job, to the budget it sets.
Each budget receives at most one such charge, no larger than itself.
Since budgets at least double,
\[
 \Makespan\le (16K+2)\sum_B B\le2(16K+2)B_{\max}.
\]
Now use $K=4096a$ and $\eta\le m^{-3}$. Appendix~\ref{sec:time}
proves the running time bound.
\end{proof}

\section{Conclusion}

We establish that the optimal competitive ratio for
online load balancing on unrelated machines in random
order is $\Theta(\sqrt{\log m})$. Our deterministic
algorithm achieves this bound both in expectation and
with high probability, requires only the number of
machines in advance, and runs in near-linear time on
every arrival order. The starting point of our approach is a simple three-stage
algorithm for unit-weight graph balancing. With two choices
per job, specifying a primary also determines the only
other available machine. With more choices, deciding
which alternatives to consider becomes a central part
of the problem. Our price mechanism addresses this issue
by maintaining a fractional schedule that guides both
the choice of a primary and the selection of alternatives
for rejected jobs.

\section*{AI Disclosure}

We developed the algorithm and its analysis through
a series of interactions with AI tools. We also used
these tools to check the mathematical arguments and
to draft and revise parts of the manuscript.
The authors take full responsibility for the contents
of this paper.

\clearpage
\appendix
\section{An Upper Bound for Unrestricted Fallback on Unit Jobs}\label{app:upper}

We now prove the general upper bound in Theorem~\ref{thm:unit}, using the
notation of Section~\ref{sec:unit}. By~\eqref{eq:exhaust}, we may assume
$B\le a$. We first establish the probabilistic history bound shared with
Section~\ref{sec:warm}.

\subsection{Counting Connected Rejections}\label{app:history}

\begin{proof}[Proof of Lemma~\ref{lem:unit-history}]
Fix a root $r$ and an integer $1\le\ell\le k_0$. To bound the probability of a
connected sequence of $k_0$ rejections with exactly $\ell$ distinct primaries,
we apply the witness-weighting method of Lemma~\ref{lem:hist} (simplified by
unit job sizes).

For each subset $J$ of at most $k_0+\ell K_0$ late positions, scan $J$ in
decreasing order starting from weight $1$, $I=\varnothing$, and $V=\{r\}$. At
position $t$, multiply the weight by
\[
 \begin{cases}
 \ee^{-K_0/2}\ind_{\{\widehat C_t\cap V\ne\varnothing\}},& \pi_t\notin I,\\
 \ee-1,& \pi_t\in I ,
 \end{cases}
\]
and add $\pi_t$ to $I$ and $\widehat C_t$ to $V$. Discard subsets with more than $\ell$
distinct primaries, and let $\mathcal W_\ell$ be the sum of weights of all remaining
subsets (including $1$ for $J=\varnothing$).

Conditioned on the suffix, every partial subset satisfies $|I|\le\ell$ and
$|V|\le V_{\max}:=1+2Rk_0(1+K_0)$. The expected extension factor at step $t$ is at
most
\[
 1+\frac{(\ee-1)B\ell}{t}
 +\frac{\ee^{-K_0/2}32BR^2V_{\max}}{t}
 \le 1+\frac{(\ee-1)B\ell+1}{t},
\]
since $\ln(32BR^2V_{\max})\le 40a<K_0/2$ (as $B\le a$, $R=2^a$, $K_0=500Ba$, and
$k_0=100a^2$). Summing over partial subsets and iterating over $t>s$ gives
$\E \mathcal W_\ell\le\exp(4Ba\ell+2a)$.

Conversely, include all $k_0$ rejections of a connected sequence.
For each of its $\ell$ primaries, consider the first of its rejections
encountered in the backward scan. All $K_0$ acceptances at that machine
occurred earlier in arrival time, so we encounter them \emph{later} in
the scan. We may include any subset of them. Each added position
repeats a primary already seen and can only enlarge $V$. The resulting
subsets are distinct and their acceptance factors sum to
$(1+(\ee-1))^{\ell K_0}=\ee^{\ell K_0}$. Thus
\[
 \mathcal W_\ell\ge\ee^{\ell K_0/2}(\ee-1)^{k_0-\ell}.
\]
By Markov's inequality and a union bound over $r$ and $\ell$, the failure
probability is at most
\[
 m\sum_{\ell=1}^{k_0}
 \exp\bigl(4Ba\ell+2a-\ell K_0/2-(k_0-\ell)/2\bigr)
 \le m\ee^{-k_0/2}\le m^{-7},
\]
using $\ln(\ee-1)>1/2$. Here the quota is used solely to identify witness
subsets after the run, never to condition the backward expectation.
\end{proof}

\subsection{Static Comparison Lists}\label{app:static}

Although the algorithm uses the full eligible set, the analysis assigns each
job a static list $C_e^{\mathrm{st}}$ constructed from the entire input. To obtain lists of
size at most $d_0=R$ that both limit per-machine list appearances and cover the
cheapest price band whenever $|C_e^{\mathrm{st}}|<d_0$, we formulate a fractional
configuration LP. In this appendix we abbreviate the static prices
$q_i^{\mathrm{st}}$ by $q_i$.

A configuration for job $e$ consists of one comparison machine in $S_e$ and
$d_0$ distinct slots. Each eligible machine offers one \emph{ordinary} slot
and $d_0$ \emph{extra} slots. A machine may serve both as the comparison
machine and as the owner of multiple slots. The load contributions are
\[
 \begin{array}{c|ccc}
 &\text{comparison}&\text{ordinary slot}&\text{extra slot}\\ \hline
 \text{load}&1&1/(Rd_0)&1/d_0 .
 \end{array}
\]
Ordinary slots encourage distinct machines, while extra slots keep the problem
feasible even for single-option jobs.

Choose a distribution over configurations for each job minimizing total
expected load subject to expected load at most $4B$ on each machine. Assigning
both the comparison and all $d_0$ extra slots of $e$ to $\sigma^*(e)$ achieves
load at most $2B$ per machine. Introduce dual multipliers $q_i-1\ge 0$ for the
capacity constraints, so a unit of load on $i$ costs $q_i$. Write
$q_{e,\min}=\min_{i\in S_e} q_i$ and let $u_e$ be the sum of the $d_0$ cheapest
slot costs for $e$. Minimizing over configurations yields the dual objective
\[
 \sum_e(q_{e,\min}+u_e)-4B\sum_i(q_i-1)
 \le 2\sum_e q_{\sigma^*(e)}-4B\sum_i(q_i-1)
 \le 4Bm-2B\sum_i q_i .
\]
Because the dual value at $q\equiv 1$ is nonnegative, optimal prices satisfy
$\sum_i q_i\le 2m$. By complementary slackness, every configuration in the
support minimizes its row cost. Thus the comparison probabilities $x^{\mathrm{st}}_{ei}$ are
supported on cheapest machines, with $\sum_i x^{\mathrm{st}}_{ei}=1$ and
$\sum_e x^{\mathrm{st}}_{ei}\le 4B$.

\paragraph{Rounding the slots.}
Leave the comparison probabilities fractional. To select the slots, route $d_0$
units of flow from each job to machines, with one unit-capacity arc per slot
and capacity $4BRd_0$ at each machine. In each row, fix arcs strictly cheaper
than the $d_0$-th cheapest slot at $1$ and strictly costlier arcs at $0$. The
slot marginals obey these constraints and respect the capacities since each
selected slot contributes at least $1/(Rd_0)$ load. By flow integrality, there
is an integral choice of $d_0$ cheapest slots per job. Let $C_e^{\mathrm{st}}$ be the set of
their distinct owners. Each machine lies in at most $4BRd_0$ lists.

\paragraph{Price bands.}
Group machines by powers of $R$, setting
\[
 b_i=\lfloor\log_R q_i\rfloor,\qquad
 b_e=\min_{i\in S_e}b_i,\qquad
 S_e^{\mathrm{low}}=\{i\in S_e:b_i=b_e\}.
\]
Then $0\le b_i\le\lfloor\log_R(2m)\rfloor$, and $S_e^{\mathrm{low}}$ contains the support of
$x^{\mathrm{st}}_{e\cdot}$. Because a cheapest machine supplies $d_0$ extra slots at cost
$q_{e,\min}/d_0$ each, every selected slot costs at most this amount. Even an
ordinary slot on $i$ costs $q_i/(Rd_0)$, so every $i\in C_e^{\mathrm{st}}$ satisfies
$q_i\le Rq_{e,\min}$ and therefore $b_i\le b_e+1$.

If $|C_e^{\mathrm{st}}|<d_0$, some machine supplied at least two slots, including an extra
slot. Every $i\in S_e^{\mathrm{low}}$ has $q_i<R^{b_e+1}\le Rq_{e,\min}$, so its ordinary
slot costs strictly less than $q_{e,\min}/d_0$ (the minimum cost of an extra
slot) and must have been selected. Thus $S_e^{\mathrm{low}}\subseteq C_e^{\mathrm{st}}$ for every short
list. For a long list all chosen slots may be ordinary, in which case
some machines in $S_e^{\mathrm{low}}$ may be missing. The argument in
Appendix~\ref{app:bandactual} instead counts all $R$ list incidences
of each such job and uses the bound on their bands.

\paragraph{Applying the history bound.}
Fix these lists before sampling the permutation. Conditioned on the ordered
suffix, the next arrival in the reverse scan is uniform in $F_t$. Among these
$t$ jobs, at most $4BRd_0$ list a given machine $i$ and at most $B$ have
primary $i$ in the prefix optimum. Hence $\widehat C_t=C_{e_t}^{\mathrm{st}}\cup\{\pi_t\}$ has size at
most $d_0+1\le 2R$ and conditional membership probability at most
$(4BRd_0+B)/t\le 32BR^2/t$. Fix an outcome on the event of
Lemma~\ref{lem:unit-history}. In particular, fewer than $k_0$ rejected jobs
list any fixed machine in $C_e^{\mathrm{st}}$, since otherwise those jobs alone would form a
connected sequence rooted there.

\subsection{Replaying Within the Lowest Price Band}\label{sec:replay}

Replay any subsequence of rejected jobs with $|C_e^{\mathrm{st}}|<d_0$ from zero, running
greedy on $S_e^{\mathrm{low}}$ with the original tie-breaking. Trace a root $r$ backwards as
in Section~\ref{sec:unithist}, marking $S_e^{\mathrm{low}}$ whenever a kept job $e$ is
encountered. Its replay receiver lies in $S_e^{\mathrm{low}}\subseteq C_e^{\mathrm{st}}$ and is already
marked, so $\widehat C_t$ meets the root or an earlier kept list. The same history
event therefore limits the number of kept jobs to $k_0-1$ for every replay,
even if the subsequence depends on the permutation.

Let $L_i^{\mathrm{rep}}$ be the replay load through the deadline of $i$,
or zero if $i$ is unmarked. For each integer $j\ge 1$, set
$N^{\mathrm{rep}}_j=\sum_i(L_i^{\mathrm{rep}}-j+1)_+$. Thus
$N^{\mathrm{rep}}_1$ counts all kept jobs. A job counted in
$N^{\mathrm{rep}}_{j+1}$ found every machine in $S_e^{\mathrm{low}}$ at
load at least $j$. Their deadlines include the moment just before that
assignment, so $L_i^{\mathrm{rep}}\ge j$ throughout the support of
$x^{\mathrm{st}}_{e\cdot}$. Distributing one unit according to $x^{\mathrm{st}}_{ei}$ gives
\[
 N^{\mathrm{rep}}_{j+1}\le 4B|\{i:L_i^{\mathrm{rep}}\ge j\}|=4B(N^{\mathrm{rep}}_j-N^{\mathrm{rep}}_{j+1}).
\]
Thus a root height $h\ge 1$ requires $k_0>N^{\mathrm{rep}}_1\ge(1+1/(4B))^{h-1}$, bounding
every replay height by
\[
 H=\left\lceil 1+\frac{\ln k_0}{\ln(1+1/(4B))}\right\rceil = O(B\ln(2a)).
\]

\subsection{From Band Replays to Actual Loads}\label{app:bandactual}

Set $G=H+8B$ and define the band-shifted loads
\[
 \widetilde L_i(t)=(\FallbackLoad_i(t)-Gb_i)_+,\qquad
 V_j=\{i:\widetilde L_i(n)\ge j\},\qquad N_j=\sum_i(\widetilde L_i(n)-j+1)_+ .
\]
Fix an integer $j\ge G+1$ and let $L^{(j)}_i(t)=(\widetilde L_i(t)-j)_+$ be the excess
above level $j$. Whenever an assignment to $v$ increases $L^{(j)}_v$, every
eligible machine had fallback load at least $j+Gb_v$ just before the assignment.
There are three cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $|C_e^{\mathrm{st}}|<d_0$ and $b_v=b_e$, the step is greedy on $S_e^{\mathrm{low}}$ for $L^{(j)}$
(all coordinates share the same shift, with no truncation).
\item If $|C_e^{\mathrm{st}}|<d_0$ and $b_v>b_e$, every comparison machine has shifted load
at least $j+G$. Charging via $x^{\mathrm{st}}_{ei}$ bounds such steps by $4B|V_{j+G}|$.
\item If $|C_e^{\mathrm{st}}|=d_0$, every listed machine lies in band at most $b_v+1$ and has
shifted load at least $j-G$. Count the $d_0$ incidences of this list
in $V_{j-G}$. Each machine appears in fewer than $k_0$ rejected lists,
so at most $(k_0/d_0)|V_{j-G}|$ such steps occur.
\end{enumerate}

Replay only type-(i) steps from zero. Its loads remain coordinatewise at most
$L^{(j)}$. Indeed, suppose the replay selects $i$. If its load there
is strictly below $L^{(j)}_i$, integrality leaves room for one more
unit. In case of equality, $i$ also wins under $L^{(j)}$ on
$S_e^{\mathrm{low}}$ since competing loads are no smaller and
tie-breaking agrees. Only type-(ii)
and type-(iii) steps can raise the sum of coordinatewise differences, each by
at most $1$. Since every replay load is at most $H$,
\[
 N_{j+H+1}=\sum_i(L^{(j)}_i(n)-H)_+
       \le 4B|V_{j+G}|+(k_0/d_0)|V_{j-G}|.
\]
Each machine in $V_{j+G}$ contributes at least $G-H=8B$ to the
left-hand side. The first term on the right accounts for at most half
of this sum. If all lists are short, type~(iii) never occurs, so
$N_{j+H+1}=0$. In general
$N_{j+H+1}\le(2k_0/d_0)N_{j-G}$. For
$a\ge 64$, $2k_0/d_0\le 2^{-a/2}$, so starting from $N_1\le mB$, the integer
tail vanishes after $O(a)$ steps of size $G+H+1$. Restoring the shift costs at
most $G\log_R(2m)$, giving $O(Ba\ln(2a))$ overall. (For $a<64$, $m$ is constant
and $n\le mB$ suffices.) Combining with the early bound and quota proves the
general upper bound of Theorem~\ref{thm:unit}. The expectation bounds follow from
$\Makespan\le mB$.

\section{A Matching Lower Bound for Three Choices}\label{app:lower}

A block of jobs sharing one rejecting primary will raise the load
of its root by $g=\Theta(\ln a)$. We attach preparation jobs that can
exhaust this primary's quota before the block arrives. Repeating the
construction across $J=\Theta(a)$ windows gives the lower bound in
Theorem~\ref{thm:unit}.

Set $B=1$, $K_0=500a$, and cutoff $\lfloor n/R\rfloor$. The prefix solver
orders jobs by increasing fixed identifier and picks the lexicographically
largest vector of assigned machine indices among integral optimal schedules.
Greedy breaks ties toward the smaller index.

\subsection{A Block with One Rejecting Primary}

Call the three jobs of Section~\ref{sec:third} a depth-one block with root $r$
and shared primary $h$. A depth-$g$ block consists of four depth-$(g-1)$ blocks
with roots $r,u,v,w$ on disjoint sets of ordinary machines sharing the same
$h$, followed by those three jobs (a depth-zero block is just $r$ and $h$, with
no jobs). Concatenate the four ordinary-machine orders (each root first in its
own order) and place $h$ last.

A depth-$g$ block has $4^g$ ordinary machines and $q=4^g-1$ jobs. Assigning
each job offline to the larger of its two ordinary machines achieves load $1$
while leaving $r$ and $h$ empty. If all block machines start at late greedy
load at least $j$ and the jobs are rejected in order, induction shows that $r$
and $h$ reach load at least $j+g$ (intervening jobs only help).

\subsection{Forcing the Recommendations}

A \emph{trial} at $r$ consists of one depth-$g$ block plus $P_0$ preparation
jobs, each eligible on $h$ and two fresh private machines below $h$ (the
larger private machine is its designated offline receiver). In every job of a
trial, the designated receiver is the middle option and $h$ is the largest.
Assign block jobs strictly decreasing identifiers in their prescribed order,
all smaller than every preparation identifier in the trial, and extend to a
global total order.

When attaching a trial at an existing root $r$, give all
new machines indices larger than those of all existing
machines. The root $r$ may be a designated receiver or
the shared primary of an earlier trial, but it is never
a designated receiver in the new trial. Hence all
designated receivers are distinct, and none is the
shared primary of any trial.

Fix a nonempty prefix and consider only the jobs it
contains. In each represented trial, assign the job with
the smallest identifier to the shared primary $h$ and
all other jobs to their designated receivers. This
assignment has makespan $1$ and is lexicographically
largest among all optimal assignments. Indeed, in
increasing order of identifier, the first job of each
trial receives its largest option, $h$. For every
subsequent job of that trial, $h$ is already occupied,
so its designated receiver is its largest remaining
option. Thus whenever an arriving job sets a new
minimum identifier within its trial, the prefix solver
recommends $h$.

\subsection{Success Probability of a Single Trial}

Generate the random order via independent uniform timestamps in $[0,1]$. Divide
$[1/2,1]$ into $J$ equal windows ($1\le J\le a$) and assign each trial a window
in advance. Set
\[
 g=\lfloor(\log_4 a)/4\rfloor,\qquad P_0=R,\qquad
 u_\ell=\left\lfloor R^{\,1/4+\ell/(4K_0)}\right\rfloor
 \quad(0\le \ell \le K_0).
\]
A trial is \emph{locally successful} if all three events below occur.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At most $u_0$ preparation jobs arrive by time $2/R$, and at least
$u_{K_0}$ by time $1/4$.
\item Each interval $(u_{\ell-1},u_\ell]$ of preparation arrival ranks contains
a new identifier minimum.
\item All $q$ block jobs fall in the assigned window in prescribed order.
\end{enumerate}
Event (i) holds with probability $1-o(1)$ by Markov's and Chebyshev's
inequalities (means $2$ and $R/4$). Conditioned on sorted arrival times, the
relative identifier order is uniform, so insertion ranks are independent and
uniform. Interval $(u_{\ell-1},u_\ell]$ misses a record with probability
$u_{\ell-1}/u_\ell=2^{-1/2000}+O(R^{-1/4})$ uniformly in $\ell$. For large $a$,
each interval contains a record with probability at least
$\alpha=(1-2^{-1/2000})/2>0$, independently across intervals. Event (iii)
involves disjoint jobs and has probability $(2J)^{-q}/q!$. Since $q\le a^{1/4}$
and $q\ln(2Jq)=o(a)$, local success has probability
\[
 p_{\mathrm{loc}}\ge\tfrac12\alpha^{K_0}(2J)^{-q}/q!\ge \ee^{-Ca}
\]
for an absolute constant $C$. Separately, by time $2/R$, total arrivals have
mean $2n/R$ and variance at most their mean, so fewer than $\lfloor n/R\rfloor$
arrive with probability at most $2R/n$. On the complementary event, every
locally successful trial receives $K_0$ late recommendations before its block
arrives, forcing all block jobs to be rejected.

\subsection{Accumulating Height Across Windows}

A request $(v,j)$ asks that $v$ reach height $jg$ by the end of window $j$.
Starting from $(r,J)$ and working backwards, for each $(v,j)$ with $j>0$ we
attach $T=\lceil\exp((C+2)a)\rceil$ trials at $v$ for window $j$, and issue a
request at window $j-1$ for every machine in their blocks (including $v$ and the shared primary of each trial). Requests with $j=0$ are vacuous.

Each request spawns at most $1+T4^g\le\ee^{C'a}$ earlier requests and uses
$T(4^g+2P_0)\le\ee^{C'a}$ fresh machines, so the total numbers of requests and
machines are at most $\exp(C''aJ)$. Taking $J=\lfloor ca\rfloor$ with
$C''c<(\ln 2)/2$ fits the construction within $m$ machines for all sufficiently
large $m$ (padding with isolated machines), and $n\ge TP_0$ gives $2R/n=o(1)$.

Because the $T$ trials at each request use disjoint timestamps, the probability
that any nontrivial request lacks a locally successful trial is at most
$m\exp(-Tp_{\mathrm{loc}})\le m\exp(-\ee^{2a})=o(1)$. Intersecting with the
cutoff event, forward induction over windows fulfills every request, giving
$\FallbackLoad_r\ge Jg=\Omega(a\ln a)$ with probability $1-o(1)$ while $\OPT=1$.

\section{A Sufficient Condition for Unrestricted Fallback}\label{app:full}

The conclusion of Proposition~\ref{prop:late} also holds
with $C_t=S_{e_t}$ for positive jobs if
$\sum_{e:\,i\in S_e}p_{ei}\le D_{\mathrm{list}}$ for every
machine $i$. We allow any primary rule that depends only
on $(F_t,e_t,U_t)$, with $F_t$ viewed as a multiset,
and satisfies the first bound in~\eqref{eq:inc}.
Bounding only $|S_e|$ does not suffice
(Proposition~\ref{prop:obstruction}).

The incident-work assumption immediately implies the second bound
in~\eqref{eq:inc}. To prove the claim, fix an offline
assignment $\sigma^*$ on labeled occurrences and modify the backward search to
mark only $\sigma^*(e)$ at each kept job $e$. In~\eqref{eq:weight}, test contact with $S_{e_t}$ only
at the first selected occurrence of each primary. After
each selected position, add only $\sigma^*(e_t)$ to $V$,
so $|V|\le 1+k$. The modification preserves the witness
argument. For each first occurrence chosen from the
history, its receiver is either the root or the offline
machine of the job that marked it. Including that marking
job therefore certifies contact. Repeats require no
contact test, and the root remains marked throughout
the argument for tiny assignments. Thus the bounds of
Lemma~\ref{lem:hist} hold for the modified histories
with the same failure probability $\delta_m$.

Let $m_r\le 1+k$ be the number of marked machines. Write $T_i$ for
the fallback weight frozen at the deadline of $i$, and let $\Delta^+$
be the sum of all increases in these weights. For each kept job sent
to $i$, greedy gives $p_{ei}T_i^-\le p_{e,\sigma^*(e)}T_{\sigma^*(e)}^-$.
Since $\sigma^*$ places at most one unit of work on each machine,
summing over kept jobs bounds their contribution by
$\sum_j T_j(n')=m_r+\Delta^+$. Tiny assignments also contribute at
most $m_r+\Delta^+$. Each assignment before or at the deadline raises
$T_i$ by $\lambda p_{ei}T_i^-$. Thus
$\Delta^+\le 2\lambda(m_r+\Delta^+)$, so $\Delta^+\le m_r$ and
$T_r(n')\le k+2$. It follows that
$\FallbackLoad_r\le\ln(k+2)/\ln(1+\lambda)\le 8K$.
(The same calculation holds for exponential weights $\exp(\lambda\bar L_i)$,
whose increment is at most $2\lambda p_{ei}T_i^-$.)

\section{A Lower Bound for Unrestricted Fallback on Unrelated Machines}\label{app:negative}
We show that restricting the list can be necessary even when every
job has at most three choices. To separate this effect from the choice
of weights, we also consider the exponential version of greedy.
It minimizes $p_{ei}\rho^{L_i}$ with $\rho=R$ for early jobs,
$\rho=\ee^\lambda$ for fallback, and $\rho=3/2$ for exceptions.
The early bound~\eqref{eq:early} holds for this version as well, since
$R^p-1\le(R-1)p$ for $p\in[0,1]$.

\begin{proposition}\label{prop:obstruction}
In the deterministic algorithm of Section~\ref{sec:seed}, replace step~3(b) of
\hyperlink{alg:phase}{Algorithm~1} by greedy on all retained options $S_e$, leaving everything else
unchanged. For infinitely many $m$, there exist instances with $\OPT=1$ and at
most three eligible machines per job on which this modified algorithm incurs
makespan $\Omega(\log m/\log\log m)$ with probability $1-o(1)$. The bound
holds with adaptive sampling or the fixed sample of
Appendix~\ref{app:lateproof}, with the greedy rule of
Section~\ref{sec:greedy-rule} or its exponential version, and
with either the price-based primary or a particular lexicographic exact
prefix optimum.
\end{proposition}

\begin{proof}
We combine a high-arity tree (forcing high load on any complete early block)
with groups whose rejected jobs all favor a single fast machine $v$ in a late
block. Loads below are in original units unless scaled by $B$.

\subsection*{Groups and One Shared Machine}

Let $a\to\infty$ through odd integers and set
\[
 m=2^{a^2-1},\qquad
 H=\left\lfloor\frac{a^2}{100\ln a}\right\rfloor,\qquad
 \Delta=m^{-1/2}.
\]
Each group $j$ has a group machine $h_j$ and $H$ private machines in rank
order. Job $(j,r)$ takes time $1$ on $h_j$ and its rank-$r$ private machine,
and time $\Delta$ on a shared machine $v$. Add a disjoint complete
$a^{12}$-ary tree of height $H$ ($T\le 2a^{12H}\le m^{0.2}$ machines)
with one unit-time job per edge, eligible at its endpoints. Index parents
before children, group machines before private machines, and $v$ last. With
$G=\lfloor(m-1-T)/(H+1)\rfloor$ groups and $n=GH+T-1$ jobs, assigning
group jobs privately and tree jobs to child endpoints yields $\OPT=1$. All
records are distinct at budgets $B\ge 1$.

\subsection*{A Long Interval of Late Assignments}

Partition the $n=\Theta(m)$ positions into $a^4$ consecutive blocks of nearly
equal size.

\paragraph{Whole groups.}
Any fixed group lands wholly inside a given block with probability at least
$(2a^4)^{-H}$, giving mean at least $G(2a^4)^{-H}\ge m^{0.92}$ whole
groups per block. By negative correlation between groups, the variance is at
most the mean. Chebyshev's inequality and a union bound ensure at least
$m^{0.9}$ whole groups in every block with probability $1-o(1)$.

\paragraph{The contribution of the tree.}
Divide each block into $H$ subblocks of nearly equal size. For a tree vertex
at height $j\ge 1$, the number of child edges in subblock $j$ is hypergeometric
with mean $\mu\ge a^8/(2H)$. By the hypergeometric lower-tail bound in the
proof of Lemma~\ref{lem:few} and a union bound, every vertex-block pair has at
least $H$ such edges with probability $1-o(1)$. In a phase with $B\ge1$,
all tree edges have scaled size $1/B$. Both greedy rules therefore
compare the numbers of earlier tree edges assigned to the two endpoints,
breaking ties toward the parent. Suppose a whole block is early in this
phase. By induction, at the start of subblock $j$ every child of a vertex
of height $j$ has early load at least $j-1$ in original units. Until the
parent reaches $j$, each arriving child edge goes to the parent. Thus
the root reaches load $H$ by the end of the block.

On the event just established, suppose $\Makespan<H$. At budgets
$B<1$ all group jobs go to $v$, and the first tree job raises $B$ to
at least $1$. Thus at most $H/\Delta+1=o(n)$ jobs arrive before
$B\ge1$. Subsequent doublings require a load overflow, so $B\le2H$.
Budgets start at least at $\Delta$ and at least double, giving at most
$\lceil3a^2\rceil$ phase starts. Each early interval at a valid budget
intersects at most two blocks, for a total of $o(n)$ positions. Thus
some late interval at a valid budget has length at least $n/(10a^2)$
for large $a$ and contains a full block.

This implication is deterministic. In the probability bounds that
follow we condition only on the history at a phase start, leaving
the final makespan and the choice of block undetermined. At any such
start with $B\ge1$ the remaining $n'$ records are uniformly ordered.
The fixed rule takes $\lfloor n'/R\rfloor$. For the adaptive rule,
consider all powers of $R$ in $(n'/R^2,n']$. By~\eqref{eq:early}
and~\eqref{eq:candidates}, except with probability $o(1)$ this list
covers every adaptive switch in the first $\lceil3a^2\rceil$ phases
with $B\ge1$.

We use the sample test and notation of Appendix~\ref{sec:rank}. Whenever
$n'\ge n/(10a^2)$, every candidate has $s=m^{1-o(1)}\ge s_0$. All records are
distinct, so $W=s!\ge Q^k$ for large $a$ (as $\ln(s!)=\Omega(s\ln s)$ and
$k\ln Q=O(a^5)$). Thus the long late interval uses primary proposals.

\subsection*{Too Many Groups Compete for the Fast Machine}

In a complete block of this late interval, assume $\Makespan<H$. For any group
fallback, the score of $v$ is at most $(\Delta/B)\exp(\lambda H)<1/B$ under
either greedy implementation, while every alternative has score at least $1/B$,
so the fallback picks $v$. Call a whole group \emph{successful} if every job
in it recommends $h_j$. Accepting all $H$ proposals would load $h_j$ to at
least $H$, so each successful group adds at least $\Delta$ load to $v$. More
than $H/\Delta$ successful groups contradict $\Makespan<H$.

\paragraph{A canonical exact prefix optimum.}
At every late prefix of the long phase, $t\ge s$ gives $(t-T)\Delta>1$. Any
schedule of makespan below $1$ would have to place all group jobs on $v$, so
the optimum is $1$. Order three-option jobs by increasing group index and then
decreasing rank, and select the lexicographically smallest optimal assignment.
Within each group, the first job in this order gets $h_j$ and all others get
their private machines (jointly feasible since the tree is disjoint). Thus any
whole group arriving in increasing rank order is successful.

Fix a block and expose its set of jobs. The relative orders of the whole groups
are independent, each increasing with probability $1/H!\ge m^{-0.04}$. In a
block with at least $m^{0.9}$ whole groups, the expected number of increasing
groups is at least $m^{0.86}$ with variance at most the mean. Chebyshev's
inequality and a union bound give at least $m^{0.8}$ such groups in every
qualifying block with probability $1-o(1)$.

\paragraph{The price-based primary.}
Fix a late prefix of the long phase and a job $e=(j,r)$ in this prefix.
We show that the interval for $h_j$ starts at $0$ and has length
$x_{e,h_j}>1/H$. The starting point follows from the machine order.
Each private machine appears in just one row, so its demand
in~\eqref{eq:update} is at most $(2+1/(Rd))/B<D$ and its price stays at $1$.
Thus every job in group $j$ faces the same three costs, and all these jobs
assign the same fraction to $h_j$.

If $q_{h_j}$ has risen, let $\xi$ be this fraction just before its last
increase. At most $H$ rows involved $h_j$. As $\widehat x\le 2x$ and
$\widehat y\le 1$, the trigger~\eqref{eq:update} gives
$H(2\xi+1/(Rd))/B>D$. The increase halves the unnormalized score of $h_j$,
changing its fraction to $\xi/(2-\xi)$. Subsequent increases of competing
prices can only enlarge it, and newly inserted rows of the group share the same
fractions. Thus
\[
 x_{e,h_j}\ge\frac{\xi}{2-\xi}\ge\frac{\xi}{2}
   >\frac14\left(\frac{BD}{H}-\frac1{Rd}\right)>\frac1H .
\]

If $q_{h_j}=1$, let $z=(\Delta q_v)^{-\nu}$. For any job $e'$ of group $j'$ in the prefix,
\[
 x_{e',v}=\frac{z}{1+q_{h_{j'}}^{-\nu}+z},
\]
which is nondecreasing in $q_{h_{j'}}$. Group $j$ thus achieves the minimum
fraction on $v$, bounded by the average over all group rows. There are at
least $t-T$ such rows, each of size $\Delta/B$ at $v$. By~\eqref{eq:stable},
\[
 x_{e,v}\le\frac{BD}{(t-T)\Delta}=o(1),\qquad
 x_{e,h_j}=\frac{1-x_{e,v}}2>\frac1H ,
\]
since $B\le 2H$ and $t\ge s=m^{1-o(1)}$. In both cases, $U_t<1/H$ forces
primary $h_j$.

\paragraph{Uniformity over possible switches.}
Fix the history at a phase start with $1\le B\le 2H$ and
$n'\ge n/(10a^2)$. For each candidate $s$, expose the unordered sample and the
ordered suffix. Consider every block wholly after the sample containing at
least $m^{0.9}$ whole groups. Under an independent uniform seed, a given whole
group has all offsets below $1/H$ with probability
\[
 \left(\frac{\lceil Q/H\rceil}{Q}\right)^H
 \ge H^{-H}\ge m^{-0.04}.
\]
Because $2H\le k$, these events are pairwise independent across groups. In
each such block, the count therefore has mean at least $m^{0.86}$ and variance
at most its mean, so fewer than $m^{0.8}$ groups occur with probability
$O(m^{-0.86})$ by Chebyshev's inequality. The block and its whole groups are
fixed under this exposure. Since $W\ge Q^k$, the conditional probability
of each seed from the sample rank is at most $2/Q^k$ by the proof of
Lemma~\ref{lem:rank}. Thus the failure probability at most doubles.

Average over the exposure and sum over at most $a^4$ blocks, two candidates per
phase, and $\lceil 3a^2\rceil$ phase starts. The total failure probability is
$o(1)$. Now choose the complete block in the actual late interval. It has
at least $m^{0.8}>H/\Delta$ successful groups under either primary,
contradicting $\Makespan<H$.
\end{proof}

\section{Price Stabilization and the Choice of Primary}\label{app:prices}

\subsection{Proof of Lemma~\ref{lem:price}}\label{app:priceproof}

\begin{proof}
We continue from the curve $G_e(w)$, thresholds $w_x,w_y,w_{e,\min}$, area
potential $\mathcal F$, and upper bound~\eqref{eq:area-upper} established in
Section~\ref{sec:stabilize}.

\paragraph{The gain from a price increase.}
We prove by induction on the sequence of insertions and price updates that
$\sum_j q_j\le 2m$ and $\mathcal F\ge 8\sum_j(q_j-1)$ hold after every step.
Initially $\sum_j q_j=m$ and $\mathcal F\ge 0$, and inserting a row adds
nonnegative area without changing prices, preserving both invariants.
Now suppose machine $i$ passes the test in~\eqref{eq:update}. Assuming both
invariants just before the update, we show that raising $q_i$ by
$\Delta=q_i(2^{1/\nu}-1)$ increases $\mathcal F$ by more than $8\Delta$.
Raising a price can only decrease $G_e(w)$ at fixed $w$ and increase the upper
integration limit, so we may ignore any extension of the interval for this
lower bound.

Fix an incident job and take $z=x_i$ or $z=y_i$ at the old prices. Follow
machine $i$'s contribution to the curve up to the point where it first
reaches $z$, namely $w=w_i z^{1/\nu}$, which is at most $w_x$ or
$w_y$, respectively. Throughout this interval the old curve is at or below
the relevant target and $i$'s contribution is uncapped up to the endpoint.
A single price step halves that contribution, so the entire loss on the
interval adds to the corresponding undiscounted area, giving a gain of at least
\begin{equation}\label{eq:gain}
 \frac12\int_0^{w_i z^{1/\nu}}(w/w_i)^\nu\,dw
 =\frac{w_i z^{1+1/\nu}}{2(\nu+1)}
 \ge \frac25 p_{ei}\Delta z^{1+1/\nu},
\end{equation}
where $\Delta\le q_i/\nu$ by convexity of $2^x$ on $[0,1]$,
and $\nu\ge4$.

The gain per unit of demand in~\eqref{eq:gain} depends on
$z^{1/\nu}$. We show that intervals for which this factor is
below $1/2$ account for little of the demand that triggered
the update. For each incident job, include the two pairs
$(c,z)=(p_{ei},x_{ei})$ and $(p_{ei}/(Rd),y_{ei})$.
All sums below run over these pairs at the old prices.
By~\eqref{eq:update} and the factor-two rounding bound,
$\sum cz>64$. Since $q_i\ge1$, we have
$p_{ei}x_{ei}^{1/\nu}\le w_{e,\min}$ and
$p_{ei}y_{ei}^{1/\nu}\le Rw_{e,\min}$. Thus
\[
 \sum_{z<2^{-\nu}}cz
 \le 2^{1-\nu}\sum cz^{1/\nu}
 \le 2^{1-\nu}(1+1/d)\sum_e w_{e,\min}
 \le 2^{1-\nu}\cdot4m\le4,
\]
using the offline assignment, the induction hypothesis, and
$2^\nu\ge2m$. The remaining intervals contribute more than
$60$ units of demand, each with $z^{1/\nu}\ge1/2$.
Summing~\eqref{eq:gain} with the backup discount, the area
therefore grows by more than $(2/5)\Delta\cdot60/2=12\Delta$.
In particular, $\mathcal F\ge8\sum_j(q_j-1)$ is preserved.
Combining this with~\eqref{eq:area-upper} gives
\[
 8\sum_j(q_j-1)\le\mathcal F\le 3\sum_j q_j
 \quad\Longrightarrow\quad \sum_j q_j\le 8m/5<2m,
\]
closing the induction. Each update raises one integer level
$\ell_i$ and the price bound implies $\ell_i\le\nu\log_2(2m)$,
so only finitely many updates are possible.

\paragraph{Independence of insertion order.}
Keep $q_i$ fixed and raise any other prices. The numerator $r_i$ stays
fixed, while $S_x$ and $S_y$ can only decrease, because
$S_{\mathrm{tail}}$ is the minimum sum remaining after deleting $d-1$
scores (padding by zeros if necessary). Rounding down to powers of two
preserves this monotonicity. Thus the left side of~\eqref{eq:update} for
$i$ cannot decrease, and inserting additional rows can only increase it.

Consider any stable grid vector for the final prefix. Just before the
first update that would exceed this vector, the coordinate being raised
is already at its target. Raising the other coordinates to their targets
and inserting the missing rows would preserve the strict inequality
in~\eqref{eq:update}, contradicting stability. The process therefore
reaches the least stable grid vector for the prefix, regardless of
insertion order. Since the test uses upper estimates, stability implies
both bounds in~\eqref{eq:stable}.
\end{proof}

\subsection{Primaries from a Symmetrized Prefix Optimum}
\label{app:exact-primary}

On a valid prefix, choose a canonical integral optimum
and average its assignment vectors over all occurrences
of each positive job type. This preserves the load of every
machine and gives identical records the same fractional
assignment. Use the current job's assignment vector to select its
primary with the offset $U_t$, and add the resulting
primary to the $y$-interval list. The backup intervals
and the price updates remain unchanged. The resulting
proposals need not form a single optimal assignment. Since the symmetrized assignment has scaled makespan at
most $1$, the two bounds in~\eqref{eq:inc} improve to
$1+n'/Q$ and $1+RdD+2n'/Q$, respectively.
The price rule and the comparisons in
Lemma~\ref{lem:loss} still use $x$.
Choosing the primary from $x$ as well saves us the cost
of solving for a prefix optimum.

\section{Derandomization from the Arrival Order}\label{app:seed}

At position $u$ the rule receives the first $s$ records in order and
the multiset $F_u$. Initialize all late loads at zero and all late
weights at one. Throughout, check for an empty retained set before
processing a new record. When maintaining prices, check the next price
before every increase, including during initialization. If the set
is empty or the price would exceed $2m$, stop and signal a restart as
in \hyperlink{alg:online}{Algorithm~2}. Zero jobs go to their first
zero-time machine and keep their positions. Write
\[
 k=a^2K,\qquad \ell=8k,\qquad s_0=(16Rk)^2.
\]
For $s<s_0$ use the exception rule of Appendix~\ref{sec:few} for all
late positive jobs. For $s\ge s_0$ the number of distinguishable
orders of the sample determines whether we use its rank for rounding
or schedule copies and exceptions separately.

\subsection{Extracting Offsets from the Sample}\label{sec:rank}

Two positive jobs have the same \emph{type} if their retained machines
and scaled processing times agree. We sort each record by machine index
and order records lexicographically, placing the common type of all
zero jobs first. If type $x$ occurs $n_x$ times among the first $s$ jobs, the
number of distinct words of types is
\[
 W=\frac{s!}{\prod_x n_x!}.
\]
Fix the unordered sample of labeled occurrences and the ordered suffix.
Each word corresponds to exactly $\prod_x n_x!$ permutations of the
sample labels. Thus the zero-based lexicographic rank of the observed
word is uniform on $\{0,\ldots,W-1\}$. Computing it requires only the
observed types.

\paragraph{Choosing the grid.}
For $s\ge s_0$, let $p$ be the least prime exceeding $s$ and put
$Q=p^2$. The algorithm can choose this grid without knowing $n'$.
We need $Q>n'$ only for the probability bound. For the sample
lengths in Lemma~\ref{lem:detlate}(iii), Bertrand's postulate gives
\[
 n'<R^2s\le s^2<Q\le 4s^2\le s^4.
\]
We represent $\mathbb F_Q$ as $\mathbb F_p[Y]/(Y^2-b')$, where $b'$
is the least positive quadratic nonresidue modulo $p$. Let
$\iota:\{0,\ldots,Q-1\}\to\mathbb F_Q$ send $i+pj$ to $i+jY$ for
$0\le i,j<p$.

\paragraph{Choosing the offsets.}
If $W<Q^k$, schedule copies and exceptions as in Appendix~\ref{sec:few}. Otherwise reduce the rank modulo
$Q^k$ to obtain a seed $Z$. Read its $k$ base-$Q$ digits from least to
most significant, padding with zeros. Apply $\iota$ to obtain the
coefficients of $g\in\mathbb F_Q[X]$ in increasing order of degree.
Initialize unit prices and stabilize on the positive rows of $F_u$
using~\eqref{eq:update}. Run step~3 of
\hyperlink{alg:phase}{Algorithm~1} after $u$ with
\[
 U_t=\frac{\iota^{-1}\bigl(g(\iota(t\bmod Q))\bigr)}{Q}.
\]
Reducing $t$ modulo $Q$ defines the rule even for $t\ge Q$.
When $Q>n'$ all the evaluation points are distinct. With a
uniform seed, evaluations at any $j\le k$ of these points are uniform
on $\mathbb F_Q^j$, since interpolation gives each vector exactly
$Q^{k-j}$ preimages.

The rank modulo $Q^k$ need not be uniform. We compare its distribution
with that of an independent uniform seed for the \emph{whole event}
of failure at some start. This avoids any independence assumption
on the offsets produced by the actual rule.

\begin{lemma}[Using the rank]\label{lem:rank}
In a valid phase, fix $s$ with $\sum_{t>s}1/t\le 2a$ and a prime
power $Q>n'$ with a fixed bijection $\iota$ as above.
The probability that $W\ge Q^k$ and the schedule using
the sample rank violates a bound of Proposition~\ref{prop:late} for
some $u\ge s$ is at most $2\delta_m$.
\end{lemma}
\begin{proof}
Write $\mathcal D$ for the unordered labeled sample and the ordered
suffix. These determine $W$ and all $F_t$ for $t\ge s$. For each seed
we can therefore run the late algorithm from every $u\ge s$, since
Lemma~\ref{lem:price} makes all the prices independent of insertion
order. Let $\mathcal B(\mathcal D)$ consist of the seeds for which at
least one of these runs violates a bound. This set is fixed before
revealing the sample order.

When $W\ge Q^k$, each seed has conditional probability at most
$\lceil W/Q^k\rceil/W\le2/Q^k$. Thus for a uniform seed $Z^*$ independent
of the entire permutation,
\[
 \Pr[W\ge Q^k,\ Z\in\mathcal B(\mathcal D)]
 \le 2\,\E\frac{|\mathcal B(\mathcal D)|}{Q^k}
 =2\Pr[Z^*\in\mathcal B(\mathcal D)]\le2\delta_m.
\]
The last inequality uses Proposition~\ref{prop:late} after averaging
over $\mathcal D$, when the permutation again has its original
distribution. No bound on the fraction of bad seeds for a particular
$\mathcal D$ is needed.
\end{proof}

\subsection{Scheduling Copies and Exceptions}\label{sec:few}

If we could split the types into two classes with many occurrences
each, interleaving the classes would give many sample orders. For
$s\ge s_0$, the test $W<Q^k$ rules this out.
Let $x$ be a most frequent sample type, breaking ties by the fixed
order. We schedule late positive copies of $x$ separately and call
all other late positive jobs \emph{exceptions}. For a short sample
($s<s_0$) we skip the test and treat every late positive job as an
exception.

\paragraph{Copies.}
Send each positive copy of $x$ to a machine minimizing
$(n_i(x)+1)p_{xi}$ over $i\in S_x$, where $n_i(x)$ counts earlier
late copies sent to $i$. This merges the sorted lists
$p_{xi},2p_{xi},3p_{xi},\ldots$ across machines. A valid offline schedule
places all copies in slots of value at most $1$, so the load from
these copies never exceeds $1$ on any machine.

\paragraph{Exceptions.}
Run $\Gr(1/2,\ExcLoad,S_e)$ on exceptions. Write $\mathcal E$ for their
set, $n_{\mathrm{exc}}=|\mathcal E|$, $\omega_i$ for the final weight
on $i$ under this rule, and $\Phi=\sum_i\omega_i$. Comparing each job
with its offline machine and bounding that machine's weight by its
final value gives
\[
 \Phi-m\le\tfrac12\sum_{e\in\mathcal E}
 p_{e,\sigma^*(e)}\omega_{\sigma^*(e)}
 \le\tfrac12(\Phi-m+n_{\mathrm{exc}}),
\]
as $\sigma^*$ puts at most one unit of work on each machine and
uses at most $n_{\mathrm{exc}}$ machines for these jobs. Hence
$\Phi-m\le n_{\mathrm{exc}}$. Since $(3/2)^{\ExcLoad_i}\le\omega_i
\le 1+\Phi-m$, the load from exceptions is at most
$\log_{3/2}(1+n_{\mathrm{exc}})$.

\begin{lemma}[Few exceptions]\label{lem:few}
Fix $s\ge s_0$, $n'<R^2s$, and $Q\le s^4$. Except with probability at
most $2\ee^{-4\ell}$, if $W<Q^k$ then at most $20\ell n'/s$ jobs in
the entire phase have type different from $x$.
\end{lemma}
\begin{proof}
Suppose at least $\ell$ sample jobs differ from $x$. We can split the types into two classes of at least $\ell$
occurrences each. If $n_x\ge\ell$, take $\{x\}$ as the first class.
Otherwise, add types to the first class until it has at least $\ell$
occurrences. Its size is then below $2\ell$, leaving at least $\ell$
occurrences in the other class. If the first class has size $h$, each
choice of its positions gives at least one word, so
\[
 W\ge\binom{s}{h}\ge\binom{s}{\ell}
   \ge(s/\ell)^\ell\ge s^{\ell/2}\ge Q^k,
\]
where $s\ge s_0\ge\ell^2$. Thus on $W<Q^k$, fewer than $\ell$ sample
jobs differ from $x$. In particular $x$ has a strict majority.

The majority type depends on the sample. To avoid a union bound over
types, pick a uniformly random position in the sample for the analysis.
For each type $z$, write $E_z$ for the number of jobs of other types
in the phase. Condition on the chosen position and its labeled job,
of type $y$. The other $s-1$ sample jobs form a uniform draw without
replacement from the remaining $n'-1$ jobs. If $E_y>20\ell n'/s$,
the number $Y$ of jobs of other types in this draw has mean
$\mu=(s-1)E_y/(n'-1)\ge10\ell$. By Hoeffding's comparison with
sampling with replacement~\cite{hoeffding},
$\E\exp(-\theta Y)\le\exp(-\mu(1-\ee^{-\theta}))$ for $\theta>0$.
Setting $\ee^{-\theta}=1-\delta$ gives
$\Pr[Y\le(1-\delta)\mu]\le\exp(-\delta^2\mu/2)$, so
$\Pr[Y<\ell]\le\ee^{-4\ell}$ at $\delta=9/10$.

Averaging over the chosen position and job gives
$\Pr[E_y>20\ell n'/s,\ Y<\ell]\le\ee^{-4\ell}$. If $W<Q^k$ and
$E_x>20\ell n'/s$, the chosen job has type $x$ with probability at
least $1/2$, in which case both inequalities hold. This proves the lemma.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:detlate}}\label{app:lateproof}

\begin{proof}
For part~(i), the ordered sample determines the type counts, the
choice of rule and, when used, every offset. All assignments, price
tests and restart tests use only observed data and fixed tie-breaking
orders. Even for an invalid budget, every successful price increase
raises one integer level and keeps it at most $\nu\log_2(2m)$.
Hence initialization and each insertion either terminate at stable
prices or signal a restart in finitely many steps. When no signal
occurs, the interval rule, the copy rule and greedy all choose from
$S_e$ for a positive job. Zero jobs are handled directly.

For part~(ii), in a valid phase the offline schedule uses only
retained options, and every prefix is valid. Compare with the
uncapped price updates of Lemma~\ref{lem:price}. At every step,
\emph{including just after the proposed update}, the lemma bounds
the sum of prices by $2m$. Thus the price check never interrupts
this run, and no retained set is empty.

For part~(iii), fix $s$ as in the lemma. Since $n'<R^2s$, we have
$\sum_{t>s}1/t\le\ln(n'/s)<\ln(R^2)=(2\ln 2)a\le 2a$. For $s\ge s_0$, the grid size from
Appendix~\ref{sec:rank} satisfies $n'<Q\le s^4$. By Lemma~\ref{lem:rank}, the probability that the
rule uses the rank and some start incurs late load greater than
$3K+8K=11K$ is at most $2\delta_m$.

If $s\ge s_0$ and $W<Q^k$, Lemma~\ref{lem:few} bounds the number of
exceptions by $20\ell R^2$ outside an event of probability at most
$2\ee^{-4\ell}$. This bound holds for all starts because it counts jobs
in the whole phase. If $s<s_0$, simply use $n'<R^2s_0$. Thus whenever the rule schedules exceptions, outside the failure event,
\[
 n_{\mathrm{exc}}\le \max\{20\ell R^2,R^2s_0\}=R^2s_0,\qquad
 \log_2(1+n_{\mathrm{exc}})\le 33+4a+6\log_2 a\le64a.
\]
Since $\log_2(3/2)>1/2$, copies and exceptions together contribute at
most $1+128a\le11K$ on any machine. The total failure probability is
at most $2\delta_m+2\ee^{-4\ell}\le3\delta_m$, since $\ell=8k$ and
$k\ge b$.
\end{proof}

\begin{samepage}
\paragraph{Known horizon.}
The fixed sample variant in Appendix~\ref{app:negative} takes
$s=u=\lfloor n'/R\rfloor$ for $n'>0$. Use the least prime $Q>n'$
and ordinary residues for $\iota$. Test $W\ge Q^k$ for every sample
length. If the test passes, use the rank. Otherwise schedule copies
and exceptions as above, using a most frequent type even for
$0<s<s_0$. For $s=0$ every positive job is an exception.

Here $n'<Q\le2n'$ and the harmonic bound follows from
Section~\ref{sec:late}. For $s\ge s_0$ we have $n'<R(s+1)\le R^2s$
and $Q\le s^4$, so both lemmas apply. For $s<s_0$ the rank bound
still applies, and $n'<R^2s_0$ bounds the exceptions directly.
Together with~\eqref{eq:early}, this gives Proposition~\ref{prop:phase}
for the fixed sample rule as well.
\end{samepage}

\section{A Near-Linear-Time Implementation}\label{sec:time}

We count exact arithmetic operations and comparisons on processing
times and loads. Seed computations use integers of polylogarithmic
bit length and take polylogarithmic time per operation on
logarithmic-length words. Compute $a$ as the least $j\ge1$ with
$2^{j^2}\ge2m$.

\subsection{Local Price Updates}

The price test~\eqref{eq:update} uses the rounded denominators in
$\widehat x_i,\widehat y_i$. Only the arriving job needs exact
interval endpoints.

Only retained options of positive jobs enter the price table.
Store $q_i^\nu=2^{\ell_i}$ and test
$2^{\ell_i+1}\le(2m)^\nu$ before scanning incident rows. Compute
$(p_{\min}/p_{ei})^\nu$ once per pair by repeated squaring. Maintain a balanced tree
per row keyed by score and machine index, augmented with subtree counts and
sums. Halving a score, finding the maximum, and summing outside the $d-1$
largest scores each take $O(\log m)$ time. Track each machine's incident rows,
its total in~\eqref{eq:update}, and the ordered set of machines above $D$.

When the score of $(e,i)$ is halved, all other terms in row $e$
of~\eqref{eq:update} remain unchanged unless $\roundd{S_x}$ or $\roundd{S_y}$
drops. Only then do we rescan row $e$. Under the price cap, the option
attaining $p_{\min}$ has score at least $(2m)^{-\nu}$, so
\[
 (2mR)^{-\nu}\le S_y\le S_x\le m .
\]
Halving one score leaves every candidate tail sum within a factor of $2$ of its
previous value, and the same holds for their minimum, the maximum score, and
both denominators. The displayed bounds let us initialize the rounded
denominators by searching $O(\nu\log(2m))$ powers of two. Thereafter
one comparison per denominator suffices to detect a drop, which is
always by one power of two. Each denominator changes rounded value at
most $O(\nu\log(2m))$ times per row.

Each machine's price level rises at most $\nu\log_2(2m)$ times per phase.
Every incident pair is thus visited $O(\nu\log(2m))$ times (for both score
changes and full rescans), at $O(\log(2m))$ time per visit including updating
the ordered set. For the arriving job we scan the exact intervals in
machine order, advancing through the $d$ query points in order as well.
This takes $O(|S_e|+d)$ time. Across all phases the price table and
queries take $O(m+(n+E)\nu\log^2(2m)+nd)$ time, including aborted
insertions.

\subsection{Computing the Sample Rank with Short Integers}\label{app:ranktime}

We implement the test and the choice of offsets in
Appendix~\ref{sec:rank}. Let $Q=p$ or $p^2$ for a prime $p>s$. When position $v$ raises
a type's multiplicity to $c$, multiply the word count by $v/c\ge 1$, tracking
its exact value until it reaches $Q^k$ and its residue modulo $Q^k$ throughout. The
intermediate product before division is at most $Q^k s$, and every divisor in
$[s]$ is invertible modulo $Q^k$ (since $Q$ is a power of a prime $p>s$).

Use a trie on sorted records, with a common key for zero jobs and a
balanced search tree for the children of each node. This creates $O(s+E_s)$ nodes, where $E_s$ counts eligible pairs in the
sample. A traversal in key order gives type ranks. Store remaining
multiplicities in a balanced tree augmented with subtree sums. If $v$ letters
remain with $W'$ possible words, the next letter has multiplicity $c$, and $g$
remaining letters are smaller, then $W'g/v$ words begin with a smaller letter
and $W'c/v$ begin with the given letter. Add the first term to the rank and
replace the word count by the second, both modulo $Q^k$. Extended Euclidean
inverses keep bit lengths at $O(k\log(Q+1))$.

For a known horizon, sieve once up to $2n$ in $\widetilde O(n)$ time and record
the next prime for each $1\le n'\le n$. In \hyperlink{alg:online}{Algorithm~2}, sieve up to
$2s$ only at a switch with $s\ge s_0$, costing $\widetilde O(s)$ (including
marking squares modulo $p$ to find $b'$). Because samples from different phases
are disjoint, these costs sum to $\widetilde O(n)$.

\subsection{Total Running Time}\label{sec:arithmetic}

\begin{proof}[Proof of the running time bound in Theorem~\ref{thm:main}]
Between drops of a rounded denominator, an unchanged score contributes the
same term to~\eqref{eq:update}, so the maintained totals trigger the exact
same sequence of price increases as evaluating~\eqref{eq:update} from
scratch. Testing $2^{\ell_i+1}\le(2m)^\nu$ is equivalent to testing
$q_i2^{1/\nu}\le2m$. Thus even on an invalid prefix both versions
stop at the same attempted update if a price would overflow.
Whenever the rule tests $W\ge Q^k$, Appendix~\ref{app:ranktime}
gives the exact outcome and, if the test passes, the exact rank
modulo $Q^k$. For these realized offsets, the exact interval queries
return precisely the primaries and lists of step~3 of
\hyperlink{alg:phase}{Algorithm~1}. Lemma~\ref{lem:rank} transfers
the guarantee of Proposition~\ref{prop:late} to this branch under
the hypotheses of Lemma~\ref{lem:detlate}(iii).

Track the next power of $R$ at each early arrival. Sorting all records
by machine index costs $O(E\log(2m))$ in total and filtering preserves
this order. Greedy scans its list and updates one weight by a factor
$1+\theta p_{ei}$. After sorting, comparing a record to the frequent
type and applying the copy rule take $O(1+|S_e|)$ time, checking
lengths first. Horner's rule uses $O(k)$ field operations per offset.
Only the analysis uses exponential weights and fractional powers of
the processing times. Each switch or load test checks just the receiver.

Initialize machine arrays once and reset only touched entries.
Each record belongs to at most one phase, including when it triggers a
restart. The bounds above include discarded price tables and all
samples. Since $\nu,d,k$ are polylogarithmic in $m$, the total cost
is $\widetilde O(m+n+E)$ on every arrival order.

\end{proof}

\begin{thebibliography}{10}
\small
\setlength{\itemsep}{1.5pt}
\bibitem{awy}
Shipra Agrawal, Zizhuo Wang, and Yinyu Ye.
\linkdoi{10.1287/opre.2014.1289}{A dynamic near-optimal algorithm for
online linear programming}.
\emph{Operations Research}, 62(4), 876--890, 2014.

\bibitem{aj}
Susanne Albers and Maximilian Janke.
\linkdoi{10.1007/s00453-021-00841-8}{Scheduling in the random-order model}.
\emph{Algorithmica}, 83(9), 2803--2832, 2021.

\bibitem{aj2}
Susanne Albers and Maximilian Janke.
\linkdoi{10.4230/LIPIcs.FSTTCS.2021.6}{Scheduling in the secretary model}.
In \emph{FSTTCS}, LIPIcs 213, article 6, 2021.

\bibitem{aspnes}
James Aspnes, Yossi Azar, Amos Fiat, Serge Plotkin, and Orli Waarts.
\linkdoi{10.1145/258128.258201}{On-line routing of virtual circuits with
applications to load balancing and machine scheduling}.
\emph{Journal of the ACM}, 44(3), 486--504, 1997.

\bibitem{abku}
Yossi Azar, Andrei Z.~Broder, Anna R.~Karlin, and Eli Upfal.
\linkdoi{10.1137/S0097539795288490}{Balanced allocations}.
\emph{SIAM Journal on Computing}, 29(1), 180--200, 1999.

\bibitem{azar}
Yossi Azar, Joseph Naor, and Raphael Rom.
\linkdoi{10.1006/jagm.1995.1008}{The competitiveness of on-line assignments}.
\emph{Journal of Algorithms}, 18(2), 221--237, 1995.

\bibitem{bpss}
Nikhil Bansal, Milind Prabhu, Sahil Singla, and Siddharth M.~Sundaram.
\href{https://arxiv.org/abs/2604.04159}{Online graph balancing and the
power of two choices}. In \emph{FOCS}, 2026 (arXiv:2604.04159).

\bibitem{bkz}
Allan Borodin, Christodoulos Karavasilis, and David Zhang.
\href{https://arxiv.org/abs/2510.18049v2}{
Deterministically simulating barely random algorithms
in the random-order arrival model}.
arXiv:2510.18049v2, 2026.

\bibitem{elias}
Peter Elias.
\linkdoi{10.1214/aoms/1177692552}{The efficient construction of an
unbiased random sequence}.
\emph{The Annals of Mathematical Statistics}, 43(3), 865--870, 1972.

\bibitem{gs}
Anupam Gupta and Sahil Singla.
\linkdoi{10.1017/9781108637435.015}{Random-order models}.
In Tim Roughgarden, editor, \emph{Beyond the Worst-Case Analysis of
Algorithms}, 234--258. Cambridge University Press, 2021.

\bibitem{hoeffding}
Wassily Hoeffding.
\linkdoi{10.1080/01621459.1963.10500830}{Probability inequalities for sums
of bounded random variables}.
\emph{Journal of the American Statistical Association}, 58(301), 13--30, 1963.

\bibitem{im}
Sungjin Im, Ravi Kumar, Shi Li, Aditya Petety, and Manish Purohit.
\linkdoi{10.1145/3626183.3659983}{Online load and graph balancing for
random order inputs}. In \emph{SPAA}, 491--497, 2024.

\bibitem{kp}
Krishnaram Kenthapadi and Rina Panigrahy.
\href{https://cs.stanford.edu/people/kngk/papers/balancedAllocationOnGraphs-SODA2006.pdf}{Balanced allocation on graphs}.
In \emph{SODA}, 434--443, 2006.

\bibitem{krtv}
Thomas Kesselheim, Klaus Radke, Andreas T\"onnis, and Berthold V\"ocking.
\linkdoi{10.1137/15M1033708}{Primal beats dual on online packing LPs in
the random-order model}. \emph{SIAM Journal on Computing}, 47(5),
1939--1964, 2018.

\bibitem{lst}
Jan Karel Lenstra, David B.~Shmoys, and \'{E}va Tardos.
\linkdoi{10.1007/BF01585745}{Approximation algorithms for scheduling
unrelated parallel machines}.
\emph{Mathematical Programming}, 46, 259--271, 1990.

\bibitem{molinaro}
Marco Molinaro.
\linkdoi{10.1137/1.9781611974782.108}{Online and random-order load
balancing simultaneously}. In \emph{SODA}, 1638--1650, 2017.
\end{thebibliography}
\end{document}